\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage[]{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=24mm]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={When adaptive sensing changes minimax demand},
  pdfauthor={Atsuo Sadahiro},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\title{When adaptive sensing changes minimax demand}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{A single price interval and matching bounds for the purchase
gap}
\author{Atsuo Sadahiro}
\date{20 December 2026}

\begin{document}
\maketitle

\begin{abstract}
A predictor may buy a fixed number of binary observations at a single price. The oracle knows the state distribution and faces the same sensing options. We compare minimax-regret purchase probabilities when the sensor list is fixed in advance and when the next sensor may depend on earlier observations. For polynomially decreasing sign sensitivity with polynomially increasing aggregate signal, the prices at which feedback raises demand eventually form either the empty set or one open interval. We characterize its endpoints, bound the purchase gap up to both boundaries, and identify the critical sensitivity scale. A comparison over all observation trees and a stopped block of sign readings give matching leading gains at near-optimal state pairs. At most two adjacent count thresholds are needed to evaluate the leading correction after reoptimization. For pure powers in the strict regime, uniform sampling of the interval yields a log-uniform limit for the normalized gap. Conditional on disagreement of the maximizing cells the limit is uniform. At critical sensitivity the number of lattice periods sampled matters. Separately, rational bounds at a finite horizon certify a positive purchase gap and a corner in adaptive demand.
\end{abstract}

\section{Model and main result}\label{model-and-main-result}

A latent state \(x\in[-1,1]\) has an unknown distribution of mean zero.
Conditional on it, the binary target and fresh readings of two types
\(Y,Z\) are independent, with respective success probabilities \[
 (1+x)/2,\qquad x^2,\qquad (1+bx)/2.
\] Misclassification costs one. Before observation a predictor buys
\(n\) readings with probability \(p\), paying \(C>0\) upon purchase.
Menu F fixes the list in advance. Menu A permits the choice of each
sensor to depend on past readings. Randomization is allowed. Regret
compares expected loss with that of an oracle knowing the distribution
and facing the same price and menu. We minimize worst-case regret. Let
\(p_i(C)\) denote an optimum for menu \(i\).

Let \(N=\log n\), \(B=b\sqrt n\). Throughout the main result assume that
for some fixed \(\alpha\in(0,1/2)\), \[
 b=n^{-\alpha+o(1)},\qquad
 \kappa=\min\{\alpha/5,(1/2-\alpha)/2\}.
\] With standard normal density and cdf define \[
 F(s)=s\Phi(-s),\quad t=\arg\max_{s\ge0}F(s),\quad
 K=F(t),\quad H=t/2-K,\quad G=t-K,\quad a=-F''(t)/8.
\] The central scalar comparison is \[
 m(b)=\min_{v>0}\{ab^2v+t\Phi(-\sqrt v)\},\qquad Q_n=tK-Bm(b).
\] Its terms measure loss from separating two small states and residual
uncertainty after sensing.

\textbf{Theorem 1 (shape and scale).} For all sufficiently large \(n\),
simultaneously for every \(C>0\), the minimizing probabilities are
unique and \(p_A(C)\ge p_F(C)\). The strict set is empty or one bounded
open interval. The exact branch test and endpoints are given in Section
4. Uniformly in price, \[
 0\le p_A-p_F=O(D_n),\qquad D_n=b^{4+4/t^2}(\log n)^{1/t^2}.
\] For a fixed positive price both choices eventually coincide. Put \[
 R_n=B^{-1}+Bb^2 n^{-\kappa}.
\] On any subsequence with \(|Q_n|/R_n\to\infty\), a negative sign gives
the empty set. A positive sign gives a nonempty interval \((C_-,C_+)\)
with \[
 C_-=\frac K B+\frac{-tK+Q_n+O(R_n)}{B^2},\qquad
 C_+-C_-=\frac{2H Q_n}{t B^2}(1+o(1)).
\] Theorem 2 in Section 4 gives matching two-sided bounds inside this
interval. A nonempty interval can coexist with a very small difference
in probabilities.

\textbf{Consequences.} For \(b=n^{-\alpha}\) the strict set is
eventually empty for \(0<\alpha\le1/6\). For \(1/6<\alpha<1/2\) its
width is asymptotic to \(2HK/B^2\). At \(b=c n^{-1/6}N^{-1/3}\) the
strict interval occurs for \(0<c<c_*=(3tK/(2a))^{1/3}\), and agreement
holds for \(c\ge c_*\). Section 5 resolves smaller displacements. The
unit-signal problem \(\alpha=1/2\) is outside this theorem.

\textbf{Guide to the results.} Sections 2 and 3 reduce the problem to
three branches and estimate the gain on the small-state branch. Section
4 proves Theorems 1 and 2 by comparing that branch with the two shared
branches. Theorem 3 then accounts for reoptimization. Its set of
candidate pairs is specified by inequalities in Section 4.2; Section 3.9
uses only those inequalities. The location of the actual maximizers
follows separately from Sections 3.1 and 3.4. Theorems 3A and 3B impose
different sensitivity sequences and use randomness only in the price.
Theorems 4 and 5 use explicit finite bounds, independently of how large
a horizon the asymptotic estimates require.

\subsection{Position relative to earlier
results}\label{position-relative-to-earlier-results}

\textbf{Decision criterion.} Sadler {[}2{]} studies when giving up money
for information is consistent with minimax regret. We compare two
specified menus across the entire price axis. The benchmark receives the
same menu as the predictor. In our predecessor {[}1{]} the majority
envelope applies at each prescribed purchase probability, and the
unit-signal analysis gives examples of strict differences. Here \(B\)
diverges. We use the same decision problem and classify the strict set
through competing least favorable pairs.

\textbf{Feedback in testing.} Harrow et al.~{[}3, Section 5{]} exhibit
finite classical discrimination gains from adaptation. Hayashi {[}4{]}
and Nitinawarat et al.~{[}5{]} analyze asymptotic discrimination with
control. In particular, in fixed-sample binary testing {[}5{]} an
open-loop stationary choice achieves the optimal maximal-error exponent
under their assumptions. An exponent does not determine the sign of a
vanishing probability difference. Here the states selected by the regret
envelope move with the horizon. For a least favorable pair the relevant
overlap has \(-\log O\) of order \(\log n\) on the small branch, so its
usual per-observation exponent tends to zero. Our use of a strict
conditional improvement is coupled to a separate argument about which
prior maximizes regret.

\textbf{Cost and timing.} Naghshvar and Javidi {[}17{]} distinguish
choosing the sample size sequentially from choosing the next experiment
adaptively. Both menus here have a fixed horizon conditional on
purchase. A first hit changes the sensor used for the remaining readings
and leaves the number of readings unchanged. Adusumilli {[}18{]} studies
costly experimentation under minimax regret with allocation and stopping
in a continuous-time limit. Here the cost is a single package price paid
before any data, and the object of comparison is the optimal probability
of paying that price when the oracle has the same menu.

\textbf{Gaussian comparisons.} Hirano and Porter {[}6{]} give limit
representations for adaptive statistical decisions. Fan, Grama and Liu
{[}7{]} study relative normal-tail approximations with control of
predictable quadratic variation. In the present problem a policy may
change the accumulated variance by changing sensors. Our proof compares
each continuation with one common upper information rate. It does not
assume concentration of the variance of every policy near that upper
rate.

Binary testing also underlies Gaussian differential privacy {[}8{]},
sharp composition estimates {[}9{]}, and fully adaptive Gaussian
composition {[}10{]}. For the limits of directly composing general
trade-off curves under adaptive selection, see Tran et al.~{[}11{]}. The
comparison below concerns a single overlap loss. We derive the needed
conditional inequality for the Bernoulli sensors and propagate it down
each tree. We do not claim a privacy guarantee or an ordering of the
entire testing trade-off curve.

\textbf{Lattice and stopping corrections.} Kolassa and McCullagh
{[}12{]} analyze continuity corrections for lattice distribution
functions. In another context, Diener and Diener {[}13{]} derive
oscillatory corrections for binomial option prices. The Fourier identity
for the periodic Bernoulli polynomial in (4) is classical {[}14{]}. Here
the lattice spacing, the tilted binomial probability and the location of
the decision boundary all vary. We bound the error uniformly in the
fractional part and then optimize the center. Sections 3.3 and 3.4
derive the midpoint property and its signed refinement.

For the final block we use the classical exponential change of measure
at a crossing, as in Wald's identity {[}15{]}. Blanchet and Glynn
{[}16{]} develop detailed corrections for all-time maxima under strong
nonlattice assumptions. Our two-valued increments are lattice-valued,
depend on the horizon and have a deterministic time limit. We use a
finite sum over first-hit times and bound the overshoot directly.

Our main asymptotic conclusions concern the shape and width of the
strict price set, the size of the purchase gap and its critical
sensitivity. Separately, the finite calculation links a change of the
maximizing state pair to a corner in the demand curve. Neither the
existence of a feedback advantage in a binary experiment nor Gaussian
approximation alone is a priority claim of this paper.

\section{From regret to three
candidates}\label{from-regret-to-three-candidates}

The coordinate \(l=B(1-p)\) is nonnegative throughout; a bounded range
means \(0\le l\le M\) with \(M\) independent of \(n\). We use \(q=l/B\)
for nonpurchase probability in the price calculations. In the lattice
calculation \(q\) instead denotes a tilted Bernoulli probability. The
kernel parameters in Section 3 are local to the overlap argument.

Let \(e(x)\) be the error of majority on \(n\) signs at \(x\ge0\), with
fair ties. Write \(L=1/2-e(1)\), \(\lambda=1-p\). A nonzero two-point
law of mean zero has states \(x,-d\), where by reflection
\(0<x\le d\le1\), and weights \(d/(x+d),x/(x+d)\). Let \(O_i\) be the
minimum sum of smaller conditional leaf masses under the two states. Set
\(w=xd/(x+d)\). The regret envelope of {[}1{]} reads \[
 D_i(p)=pC+[J_i(p)-C]_+,\quad
 J_i(p)=\max_{x,d}w[\lambda+p(e(x)+e(d))-O_i],
\] including zero as a candidate. Indeed, the two weighted state
magnitudes are both \(w\), so optimal prediction gives oracle gain
\(w(1-O_i)\). For any distribution, averaging a policy's gain over it
and its reflection gives at most the majority gain: conditional on the
revealed magnitude and symmetric sign, all magnitude readings are
simulable without information about sign, and majority is optimal. The
oracle gain is reflection invariant, so majority attains the minimax
bound. Maximization then reduces to two-point laws by linearity for each
oracle policy, including immediate prediction. Explicitly, for positive
and negative magnitude submeasures \(\mu_+,\mu_-\) with common first
moment \(m>0\), mix the above pairs with measure
\((x+d)\mu_+(dx)\mu_-(dd)/m\) and retain any mass at zero. The case
\(m=0\) is immediate.

Write \(X=Bx,D=Bd,W=Bw\). In what follows all three branches are
\textbf{scaled by \(B\)}, and their argument is \(l=B(1-p)\). Let \(I\)
be a fixed small closed neighborhood of \(t\) inside \((0,1)\).

\begin{itemize}
\tightlist
\item
  The symmetric endpoint contributes \(P(l)=lL\).
\item
  The edge \(E(l)\) maximizes the scaled pair line over \(X\in I,d=1\).
  All magnitudes are optimal there for large \(n\).
\item
  The small-state branch \(S_i(l)\) maximizes it over \(X,D\in I\),
  \(X\le D\).
\end{itemize}

\textbf{Localization.} For all sufficiently large \(n\), the maximum of
these three is \(BJ_i\). Outside a fixed bounded \(l\) range only \(P\)
is active.

To prove this, put \(k=\lfloor(n-1)/2\rfloor\). Differentiating the
binomial tail gives \[
 -e'(x)=b(2k+1)\binom{2k}k4^{-k}(1-b^2x^2)^k/2.
\] Thus \(|e'(x)|\le cB e^{-B^2x^2/4}\) and \(e(x)\le c'e^{-B^2x^2/8}\)
by integration to \(1/b\). On compact scaled intervals
\(e(s/B)=\Phi(-s)+O(n^{-1})\) through two derivatives by Stirling's
formula, expansion of the power and integration from zero. Now
\(F''(s)=(s^2-2)\phi(s)\) and the upper Mills bound gives \(F'<0\)
beyond 1. Hence \(t\) is unique. For example \(.751<t<.753\) and
\(.1699<K<.1701\) by Taylor bounds, so \(K<H<G\).

Every tree satisfies \(O\ge2e(1)x^{2n}\). Force all magnitude readings
to succeed. The original masses on these histories are at least
\(x^{2n}\) times the forced masses. In the forced experiment the
requested signs are simulated from endpoint signs with output-one
probabilities \(1/2+b(x-d)/4\pm(x+d)/4\) for the two inputs. These lie
in \([0,1]\) since \(x+d+b(d-x)\le2\). Processing cannot decrease
overlap, by summing minima. At the symmetric endpoint all signs attain
overlap \(2e(1)\). With \[
 U_x=\sup_{x\le z<1} z(e(z)-e(1))/(1-z)
\] subtract the endpoint from the unscaled pair line. The difference is
at most \[
 (1-2w)[-\lambda L+pU_x+4ne(1)].
\] Use \(w((1-x)/x+(1-d)/d)=1-2w\) and \(1-x^{2n}\le2n(1-x)\). Splitting
at \(1/2\) gives \(BU_x=O(1)\), tending to zero if \(X\to\infty\). This
bounds \(l\) at every nonendpoint maximizer.

The edge witness \(X=t,d=1\) gives at least \(K-o(1)\) on the scaled
axis by all magnitudes. Along any sequence of nonendpoint maximizers
take subsequences with extended limits of \(X,D\). If \(X\to\infty\)
then \(l\to0\) by the preceding bound and the scaled line tends to zero
by the tails. If \(D\) stays bounded, the leading upper bound is the
weighted average of \(F(X),F(D)\) with weights \(D/(X+D),X/(X+D)\). As
\(W\le X\), neither weight can vanish in this case. Thus \(X,D\to t\).
If \(X\) is bounded and \(D\to\infty\), the upper limit forces
\(X\to t\).

In the last case the derivative in \(D\) of the overlap-free scaled
bound is \[
 \frac{X^2}{(X+D)^2}[\lambda+p(e(x)+e(d))]+Wp e'(d)/B.
\] It is at least \(c/B^2\) from \(D\) to \(B\): the positive term
dominates a constant times \(D^{-2}\), and the negative part is
exponentially small in \(D^2\). Comparison with all magnitudes at
\(D=B\) forces \(B-D=O(B^2 x^{2n})\). Throughout this segment \(d-x>b\)
eventually. A magnitude outcome can simulate a sign by reporting one
with probabilities \[
 \tfrac12(1+bxd/(d-x)),\qquad \tfrac12(1-b(1-xd)/(d-x))
\] on failure and success, respectively. Thus all magnitudes are
optimal. Their all-success path contributes at least \(x^{2n}\), with
equality for total overlap at \(d=1\). Subtracting \(Wx^{2n}\) preserves
the strict increase of the upper bound. Hence \(d=1\) exactly. This
proves localization by contradiction.

\section{Uniform overlap and the small-state
optimum}\label{uniform-overlap-and-the-small-state-optimum}

For a pair \(x,-d\) use \(X=Bx,D=Bd\), \(\delta=d-x\), \(v=n\delta^2\).
On any fixed compact subinterval of \((0,\infty)\) for both \(X,D\), and
for \(0<c_1 N\le v\le c_2 N\) with fixed constants, we claim for each
fixed integer \(j\ge1\) \[
 O_A,\ O_F=2\Phi(-\sqrt v)(1+O(N^{-j})), \tag{1}
\] where the assertion applies separately to each minimum overlap. This
is a relative error even in the tail.

For one sensor let \(P_+,P_-\) be its two laws, \(U=\log(P_+/P_-)\),
\(\rho=\sum\sqrt{P_+P_-}\), and \(Q=\sqrt{P_+P_-}/\rho\). Define the
positive operator \(Tf(s)=\rho E_Q f(s+U)\) (locally \(T\) denotes the
operator). Starting with \(g(s)=e^{-|s|/2}\), the overlap of a tree is
obtained by backward recursion at initial log ratio zero, using the
child value for each outcome. This follows by factoring the geometric
mean out of the smaller path mass. Let \[
 P_r f(s)=e^{-r/8}E f(s+\sqrt r Z),\qquad Z\sim N(0,1).
\] These operators form a semigroup and \(P_r g\le g\), since \(g\) is
the minimum of two exponentials each preserved by \(P_r\). Hence
\(P_r g\) decreases in \(r\). Completing the square gives
\(P_r g(0)=2\Phi(-\sqrt r/2)\).

Write \(r_i=-8\log\rho_i\) for each sensor and \(r_Y\) for magnitude.
From the magnitude affinity \(\cos(\arcsin d-\arcsin x)\), \[
 r_Y=4\delta^2(1+O(B^{-2}+\delta^2)),\quad r_Z=O(1/n)<r_Y
\] eventually for the sign sensor. All absolute jumps are at most
\(\eta=C(B\delta+n^{-1/2})\), exponentially small in \(N\). Under \(Q\),
\(E\sinh(U/2)=0\) and \(E\cosh(U/2)=1/\rho\). Taylor expansion gives
\(E U^2=r_i(1+O(\eta^2))\), \(|E U|=O(\eta r_i)\), since
\(r_i=O(\eta^2)\).

\textbf{Accumulating the comparison error.} Set \(\epsilon=\eta\) and
\(f_s=P_s g\) for \(s\ge\epsilon^2\). For \(k=1,2,3\) we use the
relative derivative bound \[
 |f_s^{(k)}(y)|\le C_k\,\min(s,1)^{(1-k)/2} f_s(y).
\] To see this, let \(h=\min(s,1)\) and \(a_0=P_{s-h}g\). Translating
\(a_0\) by \(z\) multiplies its value by a factor between \(e^{-|z|/2}\)
and \(e^{|z|/2}\), inherited from \(g\). In differentiating the last
Gaussian convolution, subtract \(a_0(y)\) from the integrand since each
derivative of the kernel integrates to zero. The remaining difference is
bounded by \(a_0(y)|z|e^{|z|/2}/2\). Gaussian polynomial moments after
\(z=\sqrt h Z\) yield the displayed estimate, since
\(f_s(y)\ge c a_0(y)\).

The first two moments above, Taylor expansion through second order and
the matching discount \(\rho_i=e^{-r_i/8}\) give \[
 |T_i f_s-P_{r_i}f_s|\le C\eta r_i(1+s^{-1})f_s.
\] Indeed the third absolute moment with translation weight
\(e^{|U|/2}\) is \(O(\eta r_i)\), and the Gaussian counterpart is
\(O(r_i^{3/2})\). Also \(P_{r_i}f_s\ge f_s/2\) eventually. At depth
\(m\) measured from the leaves use \(s_m=\eta^2+m r_Y\). The relative
error for one more step is at most \(\beta_m=C'\eta r_Y(1+1/s_m)\).
Since \(r_Y=O(\eta^2)\) and \(nr_Y=O(N)\), \[
 \sum_{m=0}^{n-1}\beta_m
 \le C''\eta\{nr_Y+r_Y/\eta^2+\log(1+nr_Y/\eta^2)\}
 =O(\eta N).
\]

At the leaves \(P_{\eta^2}g\le g\le(1+O(\eta))P_{\eta^2}g\) by the
translation bound. By induction the overlap value function of every
depth-\(m\) tree dominates \(f_{s_m}\prod_{k<m}(1-\beta_k)\), since
\(P_{r_i} f_{s_m}\ge P_{r_Y} f_{s_m}\) and the transition is positive.
The all-magnitude tree gives the upper comparison with factors
\(1+\beta_k\) and the initial \(1+O(\eta)\). Consequently, using the
\emph{same exact} \(r_Y\) for both menus, \[
 O_i=2\Phi(-\sqrt{nr_Y}/2)(1+O(\eta N)),\qquad i\in\{A,F\}. \tag{2}
\] Removing \(\eta^2\) from the Gaussian time uses the bounded log
derivative of \(\Phi(-\sqrt r/2)\) for \(r\ge1\) by Mills' inequality.
Finally \(nr_Y=4v+O(N B^{-2}+N^2/n)\). Thus the relative error in (1) is
\(O(\eta N+NB^{-2}+N^2/n)\), smaller than every fixed inverse log power.
Multiplying it by \(N\) still gives \(O(n^{-\kappa})\).

\textbf{Optimization.} Uniformly for bounded \(l\ge0\), write \[
 f(s)=s[\lambda/2+p e(s/B)],\qquad z=\arg\max_{s\in I}f(s).
\] For large \(n\), \(f\) is strongly concave on \(I\),
\(z=t+O(B^{-1})\). The overlap-free small line is exactly the weighted
mean of \(f(X),f(D)\) with the weights of Section 2. Centering at \(z\)
with \(\Delta=D-X=b\sqrt{6N}\) loses \(O(b^2N)\) from curvature. The
all-magnitude overlap is bounded by its affinity
\(\cos(\arcsin d-\arcsin x)^n\le e^{-v/2}\). Thus at either restricted
maximum \[
 |X-z|+|D-z|=O(b\sqrt N),\qquad O_i=O(b^2N),\quad v\asymp N.
\] For the last lower bound each one-step affinity is at least
\(1-c(\delta^2+1/n)\). Induction on the tree gives the product lower
bound, and Cauchy--Schwarz bounds overlap below by half the squared
affinity. Since \(b^2N=n^{-2\alpha+o(1)}\), this requires
\(v\gtrsim N\).

Taylor expansion and weighted variance bound curvature loss below by
\(a\Delta^2\) up to \(O((b\sqrt N+B^{-1})b^2N)\), with the two-sided
estimate for a centered pair. Indeed the curvature differs from
\(F''(t)\) by \(O(b\sqrt N+B^{-1})\), and the weights differ from halves
by the same order. Also \(W=t/2+O(b\sqrt N+B^{-1})\). Apply the relative
estimate in (1) to the overlap, which is already \(O(b^2N)\). The scalar
minimizer satisfies \[
 v_b+\log v_b=2\log[t/(2a\sqrt{2\pi}b^2)]
\] by differentiating in \(v\) and using the strict decrease of
\(\phi(\sqrt v)/\sqrt v\). Thus \(v_b\sim4\alpha N\) and its tail is
\(O(b^2)\) by Mills' bound. Testing \(X,D=z\mp b\sqrt{v_b}/2\) gives the
reverse comparison. We have proved \[
 S_i(l)=f(z)-m(b)+O(b^2 n^{-\kappa}),\qquad
 f(z)=K+Hl/B+O(B^{-2}).
\] The first formula keeps the finite peak separate from the scalar
loss. On the edge the scaled line expands in one derivative as \[
 F(X)+[l(X-F(X))-XF(X)]/B+O(B^{-2}).
\] The maximum is within \(O(B^{-1})\) of \(t\), so
\(E(l)=K+(Gl-tK)/B+O(B^{-2})\).

\textbf{A sharper bound at an optimum.} In fact \(O_i=O(b^2)\) at each
restricted maximizer. Compare it with the centered pair at \(v+2\),
which remains in the same asymptotic range. The increase in curvature
loss is at most \(2ab^2+o(b^2)\) by the preceding one-sided and centered
estimates. The new overlap penalty is at most \((e^{-1}+o(1))\) times
the old one, since \(W\to t/2\) and
\(\Phi(-\sqrt{v+2})/\Phi(-\sqrt v)\to e^{-1}\) by Mills' estimate.
Optimality proves the bound. Now evaluate F at the A maximizing pair. By
(2) the gain at this same pair is at most \(O(\eta N)\) times its
overlap penalty. Since \(\eta=O(b\sqrt N)\), we obtain \[
 0\le S_A-S_F=O(b^3N^{3/2}). \tag{3}
\] This argument cancels the common Gaussian comparison time before it
is replaced by \(4v\).

\subsection{Location of the optimizing
states}\label{location-of-the-optimizing-states}

The following two-sided estimate applies to the restricted branches even
when a common competitor conceals their difference in the full envelope.
Define \[
 D_n=b^{4+4/t^2}N^{1/t^2}.
\] We prove \(S_A(l)-S_F(l)\asymp D_n\) throughout each fixed bounded
\(l\) range for all large \(n\), with positive comparison constants
independent of \(l,n\).

\textbf{Location to additive precision.} At a maximizing pair for either
menu, put \(g_b(v)=ab^2v+t\Phi(-\sqrt v)\). The preceding two-sided
bounds on the restricted optimum and the one-sided curvature bound give
\[
 0\le g_b(v)-g_b(v_b)=O(b^2n^{-\kappa}).
\] Indeed the overlap error is relative and is multiplied by at most
\(O(b^2N)\), and the Taylor error has the same stated order or smaller.
As \[
 \frac{g_b'(v)}{ab^2}=1-e^{-(v-v_b)/2}\sqrt{v_b/v},
\] integrating on either side of \(v_b\) first gives \(|v-v_b|<1\)
eventually and then \(|v-v_b|=O(n^{-\kappa/2})\). In particular \[
 e^{-v/2}\asymp b^2\sqrt v,\qquad v\sim4\alpha N .
\]

\subsection{One lattice suffices for both
optimizers}\label{one-lattice-suffices-for-both-optimizers}

Let \(O_Y\) be the overlap of the all-magnitude list. We analyze only
that list by Fourier inversion. A pointwise comparison with its smoothed
loss then controls both optimal menus, even if the fixed optimum were to
mix sensors. We establish purity of that optimum separately below.

Write \(u=\log((1-x^2)/(1-d^2))\) and \(h=u+2\log(d/x)\). The log ratio
after \(n\) magnitudes and \(j\) successes is \(nu-hj\). Write
\(\{y\}=y-\lfloor y\rfloor\). Hold \(\Delta=D-X=b\sqrt v\) fixed at a
restricted optimizer's separation, and vary the center \(z_0=(X+D)/2\)
near \(t\). Put \[
 A_n=\rho_Y^n,\quad q=xd/\rho_Y,\quad
 \sigma_n^2=nh^2q(1-q),\quad\tau=nu/h.
\] Under the normalized geometric mean, the success count is binomial
with parameter \(q\). For its single log increment use characteristic
function \(\psi_Y(s)=E_{Q_Y}\exp(isU_Y)\) and \(\chi_Y=\rho_Y\psi_Y\).
Uniformly for the stated centers, \[
 \sigma_n^2\sim 4v,\qquad h\sim2b\sqrt v/z_0,\qquad A_n\asymp b^2\sqrt v.
\] The last relation follows from the estimate for \(v\) above. Let
\(I_n=(2\pi)^{-1}\int_{-N}^N\chi_Y(s)^n/(1/4+s^2)\,ds\). The notation
\(\varepsilon_n\) denotes an error scale bounded by \(O(n^{-\gamma})\)
for some fixed \(\gamma>0\), allowed to decrease from line to line.

\textbf{Lattice term.} With \(P_2(y)=(\{y\}-1/2)^2-1/12\), \[
 O_Y=I_n+\frac{A_n h^2}{2\sqrt{2\pi}\sigma_n}
       [P_2(\tau)+O(\varepsilon_n)]. \tag{4}
\] Indeed the Fourier transform of \(g(y)=e^{-|y|/2}\) is
\((1/4+s^2)^{-1}\). Partition the real line into cells centered at
\(2\pi j/h\) with radius \(\pi/h\). At displacement \(s\) in such a cell
the characteristic factor is \(\psi_Y(s)^n e^{2\pi i j\tau}\). Its
modulus is at most \(e^{-cv s^2}\) by \[
 |\psi_Y(s)|^2=1-4q(1-q)\sin^2(hs/2).
\] The discarded region \(|s|>N\) in all cells costs at most
\(A_n e^{-cvN^2}\) by kernel integrability. For \(j\ne0\) the kernel on
the retained window is \(h^2/(4\pi^2j^2)\) with relative error
\(O(Nh)\). On this window
\(\psi_Y(s)^n=e^{-\sigma_n^2s^2/2}(1+O(\varepsilon_n))\): the mean term
costs \(O(N\eta v)\) and the third-order log remainder \(O(N^3\eta v)\)
by the moment estimates in Section 3. Integrate the Gaussian and sum the
absolutely convergent Fourier series
\(\sum_{j\ne0}e^{2\pi i jy}/(4\pi^2j^2)=P_2(y)/2\), obtained by two
integrations by parts. This proves (4), including at integer thresholds.

\textbf{Uniform error at the seam.} More explicitly, the error inside
the brackets in (4) is bounded in absolute value by \[
 C\left[Nh+\eta v(N+N^3)+(\sigma_n/h^2)e^{-cvN^2}\right].
\] Indeed for \(j\ne0\), relative kernel error on the retained window is
at most \(C(Nh/|j|+h^2/j^2)\) by direct division. The Gaussian integral
is at most \(C/\sigma_n\), and the weights \(j^{-2}\) are summable. The
phase factors have modulus one even at an integer. The same Gaussian
bound absorbs the tails after the change of window, reducing \(c\) if
necessary. Since \(v\asymp N\) and \(\eta=O(b\sqrt N)\), the bracket
error is \(O(b N^{9/2})\) uniformly. This estimate concerns function
values. It does not justify differentiating the periodic remainder
through a change of threshold.

\textbf{A separate check of the corner.} At \(\tau=j\) an integer, the
two binomial count masses agree at \(j\). Denote the common mass by
\(p_j\). Only this count changes the minimizing side locally. Its log
ratio is \(h(\tau-j)\), so the jump of the derivative of \(O_Y\) in the
increasing \(\tau\) coordinate (right minus left) is exactly \(-h p_j\).
At the tie \(p_j=A_n\Pr_{q}\{\operatorname{Bin}(n,q)=j\}\). The count
differs from \(nq\) by \(O(\eta v/h)=O(v)\) by the tilted mean estimate.
Stirling gives \(p_j\sim A_n h/(\sqrt{2\pi}\sigma_n)\) since the count
standard deviation is of order \(1/b\). This reproduces the sign and
magnitude of the corner in (4) directly: the periodic polynomial has
derivative jump \(-2\).

\textbf{Moving the center.} Denote by \(V\) the weighted mean of
\(f(X),f(D)\) from Section 3 and put \[
 U_0=V-WI_n,\quad M_0=\frac{WA_n h^2}{2\sqrt{2\pi}\sigma_n},
 \qquad \tau=nu/h .
\] Here \(M_0\asymp b^4 v\) and \(\tau'\sim2z_0/b^2\), where primes mean
center derivatives. The function \(U_0\) has bounded first two
derivatives and \(|M_0'|\le C M_0\). To justify these uniform bounds,
expanding the logarithms gives \(u/h=B^{-2}(z_0^2+O(\Delta^2+B^{-2}))\)
through two derivatives. Also \(n\log\rho_Y=-v/2+O(v/B^2)\) through two
derivatives by the arcsine formula. The factors \(B^2q\) and
\(h/\Delta\) and their reciprocals have bounded first two derivatives by
their explicit formulas. Finally \[
 \chi_Y(s)=\rho_Y e^{isu}(1+q(e^{-ish}-1)).
\] In its expansion the linear coefficient is \(i\rho_Y(u-qh)\), with
\(u-qh=O(qh^3)\) through two center derivatives. This follows by
expanding \((1-q)\sinh(u/2)+q\sinh((u-h)/2)=0\), using \(u=O(qh)\)
through two derivatives. Expanding the remaining terms for \(|s|\le N\)
shows that the first two derivatives of \(\chi_Y\) are
\(O((v/n)(1+|s|^3))\). Differentiation of the finite integral now bounds
the derivatives of \(I_n\) by \(A_n\) times a polynomial in \(N\), which
tends to zero. This verifies the asserted smoothness without
differentiating a fractional part.

\subsection{A comparison valid for every feedback
tree}\label{a-comparison-valid-for-every-feedback-tree}

At a restricted optimizer for either menu, write \(a_0=d^2-x^2\),
\(d_\tau={\rm dist}(nu/h,\mathbb Z)\) and \[
 \lambda_0=\frac{n a_0}{2t^2},\qquad
 \lambda=\lambda_0(1-10/v).
\] In this subsection \(\lambda\) is a smoothing parameter. We have \[
 \lambda_0=\frac{\sqrt v}{bt}(1+o(1/v)),\qquad
 \lambda_0 h=\frac{2v}{t^2}+o(1).
\] Indeed \(X,D=t+O(b\sqrt N+B^{-1})\) and \(\Delta=b\sqrt v\). All
polynomially small errors here are smaller than every fixed inverse
power of \(v\).

\textbf{One-step inequality.} Put \(K_i=g-T_i g\) for the testing
operators in Section 3. These are nonnegative because \(T_i\) preserves
both exponentials \(e^{\pm y/2}\). In particular \[
 K_Y(y)=(d^2e^{-y/2}-x^2 e^{y/2})_+\qquad(y\ge0).
\] This follows by subtracting the contribution of the success outcome
when it reverses the sign of the log ratio. The function \(K_Z\) is
supported on \(|y|\le C/\sqrt n\) and its integral is \(4(1-\rho_Z)\) by
translation invariance. We claim \[
 \int K_Y(y)e^{-\lambda |y|}\,dy
 \ \ge\ \int K_Z(y)e^{\lambda |y|}\,dy . \tag{5}
\] On the left, integrate the untruncated expression over the positive
half-line to obtain the lower bound \[
 \frac{d^2}{\lambda+1/2}-\frac{x^2}{\lambda-1/2}
 =\frac{a_0}{\lambda}
 \frac{1-(d^2+x^2)/(2\lambda a_0)}{1-1/(4\lambda^2)} .
\] Here \((d^2+x^2)/(2\lambda a_0)=(t^2/2+o(1))/v\). The bound is at
least \((2t^2/n)(1+5/v)\) eventually. On the right the sign affinity is
the cosine of \((\arcsin(bx)+\arcsin(bd))/2\), so the integral is at
most \(4(1-\rho_Z)e^{C\lambda/\sqrt n}=(2t^2/n)(1+o(1/v))\). This proves
(5).

Smooth with the positive kernel \[
 k_\lambda(y)=\frac{\lambda^2-1/4}{2\lambda}e^{-\lambda|y|},\qquad
 F_\lambda=k_\lambda*g=g-\frac{1}{2\lambda}e^{-\lambda|\cdot|}.
\] The last identity follows by splitting the integral at zero and the
argument. This positive kernel has exponential moments at \(\pm1/2\)
equal to one. Since \(k_\lambda(s-y)/k_\lambda(s)\) lies between
\(e^{-\lambda|y|}\) and \(e^{\lambda|y|}\), (5) implies
\(T_Y F_\lambda\le T_Z F_\lambda\) everywhere. The operators commute by
translation invariance. Hence at any log ratio, every depth-\(m\) tree
with terminal function \(g\) has value at least \(T_Y^m F_\lambda\): the
base is \(g\ge F_\lambda\), and for the induction use positivity on each
child followed by \(T_i T_Y^{m-1}F_\lambda\ge T_Y^m F_\lambda\). This
comparison is specific to the smoothed loss.

It follows that \[
 0\le O_Y-O_A\le
 \frac{A_n}{2\lambda}E_{Q_Y^{\,n}}\exp[-\lambda|nu-hJ_Y|]
 \le C b^4 e^{-\lambda h d_\tau}. \tag{6}
\] Here \(O_Y\) is the all-magnitude overlap and \(J_Y\) is the tilted
success count. The largest binomial mass is \(O(b)\) by Stirling at its
mode, since the variance is of order \(b^{-2}\). Sum two geometric
series starting at distance \(d_\tau\), and use \(A_n\asymp b^2\sqrt v\)
and \(1/\lambda\asymp b/\sqrt v\).

\textbf{Midpoint lemma for both menus.} At every restricted maximizer of
either menu, \[
 e_0=|\{\tau\}-1/2|=O(1/v).
\] Indeed the all-magnitude scaled line by (4) is \[
 U_0+M_0/12-M_0 e_0^2+O(M_0\varepsilon_n).
\] By (6) its improvement in either menu is between zero and \(Cb^4\).
Bracket the maximizing center by two half-integer phases, each within
\(O(b^2)\) by the derivative of \(\tau\). The comparison centers are
admissible since the optimizer is asymptotically interior. Interpolating
their all-magnitude values at the original center gives at least
\(U_0+M_0/12-O(b^4+M_0\varepsilon_n)\) by the derivative bounds.
Optimality gives \(M_0e_0^2=O(b^4)\), so \(e_0=O(v^{-1/2})\). Thus
\(d_\tau\ge1/3\) eventually and (6) reduces the possible improvement at
the optimizer to \(O(M_0\varepsilon_n)\). This uses no midpoint
assumption at the comparison centers.

Now compare with all-magnitude lists at centers one full period to the
left and right. At either displaced center the phase penalty has the
same fractional factor. The two distances are comparable to \(b^2\).
Taylor expansion on each side and optimality give \[
 |U_0'|\le C(b^2+M_0+M_0\varepsilon_n/b^2)=O(b^2).
\] Moving instead to the nearest half-integer phase takes distance
\(O(b^2e_0)\). Thus \(M_0e_0^2\le C(b^4e_0+M_0\varepsilon_n)\), proving
the lemma because \(M_0\asymp b^4v\).

At the adaptive optimizer \(\lambda h d_\tau=v/t^2+O(1)\). Test the
fixed menu there with all magnitudes to obtain \[
 S_A-S_F\le C b^4 e^{-v/t^2}\asymp D_n . \tag{7}
\] The order comparison concerns the bounding expression, using
\(e^{-v/2}\asymp b^2\sqrt v\) and \(v\asymp N\).

\subsection{Signed displacement inside a lattice
cell}\label{signed-displacement-inside-a-lattice-cell}

The midpoint estimate determines the order of the purchase gap. A finer
calculation determines the direction of displacement as well. We keep
the separation of the given restricted optimizer fixed throughout this
calculation. The smooth reference center may therefore differ between
the two menus.

Let \(z_c\) maximize \(U_0\) locally near \(t\), write
\(\tau_c=\tau(z_c)\), and let \(j=\lfloor\tau\rfloor\) at the optimizer.
Let \(\varepsilon_n\) denote a polynomially small error as in Section
3.2, with the exponent allowed to decrease. Then \[
 \boxed{\ \{\tau\}-\tfrac12
 =\frac{\tau_c-j-1/2}{v+1}+O(\varepsilon_n)\ },\qquad
 |v(\{\tau\}-1/2)|\le\tfrac12+o(1).
\] Moreover \(j+1/2\) is the nearest half-integer to \(\tau_c\) up to a
polynomially small error in squared distance. At a near tie this
statement need not select a unique cell.

\textbf{Proof.} On a fixed small neighborhood the smooth derivatives in
Section 3.2 give \(U_0''=F''(z_0)+O(\varepsilon_n)\) and
\(U_0'=F'(z_0)+O(\varepsilon_n)\). Indeed \(V\) converges through two
derivatives by the majority estimates, and the differentiated central
integral decays polynomially. Strict concavity gives a unique interior
\(z_c=t+O(\varepsilon_n)\). The full-period comparison gives
\(z_0-z_c=O(b^2)\), hence \(\tau-\tau_c=O(1)\).

On every bounded window about \(\tau_c\), the leading curvature and
periodic coefficients can be made explicit. From
\(v-v_b=O(n^{-\kappa/2})\) and the scalar root equation, \[
 A_n=\frac{2a\sqrt{2\pi}}{t} b^2\sqrt v(1+O(\varepsilon_n)),\qquad
 M_0=\frac{a}{t^2}b^4v(1+O(\varepsilon_n)).
\] The second identity uses \(W\sim t/2\), \(\sigma_n\sim2\sqrt v\) and
\(h\sim2b\sqrt v/t\), all with polynomial relative precision.
Integrating \(U_0''=-8a+O(\varepsilon_n)\) around \(z_c\) and using
\(\tau'=(2t/b^2)(1+O(\varepsilon_n))\) gives \[
 U_0(z_0)=U_0(z_c)-\frac{a b^4}{t^2}(\tau-\tau_c)^2+O(b^4\varepsilon_n).
\] Consequently after subtracting the scaled all-magnitude line from
\(U_0(z_c)+M_0(z_c)/12\) and dividing by \(ab^4/t^2\), the loss is \[
 (\tau-\tau_c)^2+v(\tau-j-1/2)^2+O(\varepsilon_n).
\] Here \(v=O(\log n)\) is absorbed by decreasing the exponent in the
error. Only values of the lattice expansion are used. At the actual
optimizer the same formula holds for its menu by (6) and the midpoint
lemma, since \(d_\tau\ge1/3\) there. At comparison points the
all-magnitude line alone is feasible.

The quadratic in this cell has its minimum at
\(y_j=j+1/2+(\tau_c-j-1/2)/(v+1)\), inside the cell eventually. The
excess is exactly \((v+1)(\tau-y_j)^2\). Comparing to the all-magnitude
value at \(y_j\) proves the signed formula after taking a square root.
The minimum loss in the quadratic is \(v(\tau_c-j-1/2)^2/(v+1)\).
Comparing also to the nearest half-integer's cell yields the distance
assertion and the bound \(1/2+o(1)\). The reference phase is computed at
the same separation, not by substituting the leading approximation \(t\)
for \(z_c\) inside the fractional part.

\subsection{Excluding fixed lists containing
signs}\label{excluding-fixed-lists-containing-signs}

At a restricted F maximizer, we show that every best fixed list consists
only of magnitudes. This does not require an expansion of a mixed-list
characteristic function.

\textbf{Strict cost of a substitution.} Define
\(D_f=(T_Z-T_Y)F_\lambda\). It is nonnegative everywhere by (5), and \[
 D_f(s)\ge c a_0\qquad (h/4\le s\le 3h/4).
\] Indeed \(D_f=k_\lambda*(K_Y-K_Z)\). On \([h/8,7h/8]\),
\(K_Y(y)\ge c a_0\) since \(K_Y(y)=d^2 e^{-y/2}(1-e^{y-h+u})\) there,
\(u/h=o(1)\) and \(d^2 h\sim a_0\). The kernel places mass bounded below
in a radius \(h/8\) about zero as \(\lambda h\to\infty\). The sign term
is at most \(C\lambda e^{-\lambda h/4}e^{C\lambda/\sqrt n}/n=o(a_0)\) by
the support and integral bounds and \(\lambda/n=O(a_0)\).

Put \(R_0=\lfloor B^2/v\rfloor\). For each \(0\le j<R_0\), \[
 (T_Z^j T_Y^{n-j-1}D_f)(0)\ge c A_n b a_0 .
\] To see this let \(k=n-j-1\). Then \(ku/h=\tau-O(1/v)\) and its
fractional part is \(1/2+O(1/v)\). Under the tilted magnitude law count
\(\lfloor ku/h\rfloor\) has probability at least \(cb\). Indeed its
distance from the mean \(kq\) is \(O(1+\eta v/h)=O(1+v)\) by the mean
log bound while its standard deviation is comparable to \(1/b\), so
Stirling's formula applies. Its log ratio lies in \([.4h,.6h]\).
Independently, the tilted sum of \(j\) sign logs has second moment
\(O(j/n)\) and hence lies within \(h/10\) of zero with probability
tending uniformly to one since \(j/(nh^2)=O(v^{-2})\). The product
affinity is at least \(A_n\) by \(\rho_Z\ge\rho_Y\). This proves the
bound.

\textbf{Many signs.} A fixed list with \(r\ge R_0\) signs has overlap at
least \((T_Z^r T_Y^{n-r}F_\lambda)(0)\). Subtract
\((T_Y^nF_\lambda)(0)\) and telescope using commutation. Each summand is
nonnegative and the first \(R_0\) contribute at least \[
 c R_0 A_n b a_0\asymp b^4,
\] since \(a_0\sim 2t b\sqrt v/B^2\). By (6) and the midpoint lemma the
loss from replacing \(g\) by \(F_\lambda\) on the all-magnitude list is
\(o(b^4)\). Thus the mixed list is strictly worse.

\textbf{Few signs.} Write \(k=n-r\) for \(1\le r<R_0\). Place the signs
last. Every prefix log ratio \(ku-jh\) has absolute value at least
\(.4h\). Under either state the sign suffix has mean \(O(r/n)=o(h)\) and
bounded independent jumps of size \(O(n^{-1/2})\). The probability of a
reversal at any prefix is at most \(2\exp(-cnh^2/r)\le2\exp(-c'v^2)\) by
the bounded-sum exponential inequality. Thus the total reduction of
overlap from using those signs instead of stopping is at most that
quantity: at each prefix the gain is bounded by the smaller prefix mass
times its conditional reversal probability under that state.

Replace the \(r\) signs by magnitudes. Choose the prefix count
\(j=\lfloor ku/h\rfloor\), whose log is between \(.4h\) and \(.6h\). Its
mass under \(-d\) is at least \(cb e^{-v/2}\): under the geometric-mean
law the count is binomial with variance comparable to \(b^{-2}\), and
its distance from the mean is \(O(1+\eta v/h)=O(1+v)\) by the mean log
bound. Stirling's formula gives mass at least \(cb\) and undoing the
tilt gives the stated factor. Exactly one suffix success has probability
at least \(cr/B^2\) under \(-d\) and takes the total log below \(-.3h\)
since \(ru/h=O(1/v)\). Hence the reduction from stopping is at least
\(cb e^{-v/2}hr/B^2\), which dominates the sign bound since
\(v\asymp N\). This contradicts optimality. Thus \(k=n\).

\subsection{A stopped suffix attaining the same
order}\label{a-stopped-suffix-attaining-the-same-order}

Take the F optimizer and reserve \(m=\lfloor B^2/t^2\rfloor\) final
magnitudes. We have \(mu/h=1+o(1/v)\) and \(h=(2b\sqrt v/t)(1+o(1/v))\).
Put \(s_0=\lceil nu/h\rceil-nu/h=1/2+O(1/v)\). Select prefixes with
exactly \(\lceil nu/h\rceil\) successes among the first \(n-m\)
observations. Their log ratio is \(R=-mu-s_0h\). Every original
continuation has negative final log. The selected prefix probability
under \(x\) is at least \(cb e^{-v/2}\): the count is within \(O(1+v)\)
of the tilted mean by the mean log bound, the variance is comparable to
\(b^{-2}\), and \(R=O(h)\). Apply Stirling and undo the tilt as in the
preceding prefix estimate.

On the selected prefixes use signs until the partial sum of their log
increments minus \(u\) per reading first reaches \[
 a_* = s_0 h+h/v,
\] or until the block ends. After a hit, spend any remaining
observations on magnitudes. If all these remaining magnitudes fail, the
final log is at least \(h/v\). The conditional probability of these
failures under \(x\) is at least \((1-x^2)^m\), bounded away from zero.

\textbf{Probability of a hit.} Under state \(x\) let \(U_Z\) denote the
sign log increment and \[
 \Lambda(z)=\log E_x \exp(z(U_Z-u)),\qquad
 \sigma^2={\rm Var}_x U_Z=\frac{4t^2}{n}(1+o(1/v)).
\] Its unshifted mean is \(O(1/n)\) by the Bernoulli relative entropy
formula and \(|U_Z|\le C/\sqrt n\). Put \(z_0=2u/\sigma^2\). Then
\(z_0/\sqrt n=O(\sqrt v/B)=o(1/v)\) and \(1/(nu)=o(1/v)\). Uniformly on
\([0,2z_0]\) Taylor expansion gives \[
 \Lambda(z)=(-u+O(1/n))z+\sigma^2 z^2/2+O(z^3 n^{-3/2}),
\] with corresponding derivative errors of orders \(O(z^2n^{-3/2})\) and
\(O(zn^{-3/2})\) for the remainder, by bounded tilted third moments.
Strict convexity gives a unique positive zero \(\gamma=z_0(1+o(1/v))\),
with \(\Lambda'(\gamma)=u(1+o(1))\) and \(\Lambda''(\gamma)=O(1/n)\). In
particular \(\gamma h=2v/t^2+o(1)\).

Under the iid exponential tilt by \(\gamma\), the drift-adjusted sum at
time \(m\) has mean \(h(1+o(1))\) and variance \(O(b^2)=o(h^2)\). It
exceeds \(a_*=(1/2+o(1))h\) with probability tending to one. On a hit
the overshoot is at most \(C/\sqrt n\). Summing the change of measure
over the disjoint first-hit times, and using \(\Lambda(\gamma)=0\),
gives \[
 \Pr_x(\text{hit by }m)\ge (1-o(1))e^{-\gamma(a_*+C/\sqrt n)}
 \ge c e^{-v/t^2}.
\] For clarity, the exact finite path sum behind this bound is as
follows. Under \(x\), let \(H_j\) denote the probability of first
hitting at \(j\) signs. Conditional on a selected prefix, the reduction
divided by its \(x\) mass is at least \[
 (1-e^{-h/v})\sum_{j=1}^m H_j(1-x^2)^{m-j}.
\] The exponent \(m-j\) counts only readings after the stop. A path that
never hits contributes a nonnegative amount and is omitted. This
argument uses the original law after the hit, with no likelihood tilt on
the remaining magnitudes.

\textbf{Gain.} The old sum of minima below a selected prefix equals its
\(x\) mass. The hit followed by no magnitude success reduces this sum by
at least that mass times \(c e^{-v/t^2}(1-e^{-h/v})\). Combining all
selected prefixes yields \[
 O_F-O_A\ge c b e^{-v/2} (h/v)e^{-v/t^2}
 \asymp b^4 e^{-v/t^2}\asymp D_n .
\] We used the purity conclusion for the fixed list. Since \(W\to t/2\)
at this pair, evaluation of the adaptive menu there proves the matching
lower bound for the restricted branches. The two bounds may use
different optimizing pairs, since both have \(v=v_b+o(1)\).

\textbf{The coefficient for one event.} The signed displacement permits
a more precise statement for the constructed event alone. Put
\(r=\{\tau\}-1/2\) at the F optimizer. Replace the block length by
\(\lfloor(1/2+v^{-1/4})B^2/t^2\rfloor\) and the extra margin \(h/v\) by
\(\beta h/v\) for fixed \(\beta>0\). Let \(G_{\rm event}\) be the
contribution to the scaled line from the selected prefixes, a hit, and
no subsequent magnitude success. Then \[
 G_{\rm event}=(1+o(1))\,\frac{2a\beta}{t^2}
 \exp\!\left(\frac{2vr-2\beta}{t^2}\right)b^4 e^{-v/t^2}.
\] Indeed the prefix count is still within \(O(1+v)\) of its tilted
mean, so Stirling and the formula for \(A_n\) give prefix probability
\((1+o(1))(2a/t^2)b^3\sqrt v\) under \(x\). We used
\(\rho_Y^{-m}=1+o(1)\) and \(R=o(1)\). Under the exponential tilt the
mean at time \(m\) now exceeds the target by \((1+o(1))h v^{-1/4}\),
which dominates its standard deviation. Here the earlier Taylor bounds
sharpen the tilted drift to \(u(1+o(1/v))\). The same variance estimate
at time \(\lfloor(1/2-v^{-1/4})B^2/t^2\rfloor\) bounds the probability
of any earlier hit by \(O(v^{-1/2})\) using the maximal inequality for
centered independent sums. The likelihood weight at a hit is uniformly
\(e^{-\gamma a_*}(1+o(1))\) with the modified \(a_*\), so these
concentration statements transfer conditionally on hitting. The
remaining magnitude failure probability tends to one in conditional mean
because the remaining length is \(o(B^2)\) in probability. The overshoot
is \(o(h/v)\), making the fractional gain \((1+o(1))\beta h/v\) on this
event. Multiplication by \(W\sim t/2\) gives the formula.

The best fixed margin in this event bound is \(\beta=t^2/2\). In
particular \[
 \liminf_{n\to\infty}
 \frac{S_A(l)-S_F(l)}{b^4\exp(-v_b/t^2)}
 \ \ge\ a\exp(-1-1/t^2)
\] along any bounded sequence of \(l\), by the signed bound
\(|vr|\le1/2+o(1)\). This is a one-sided coefficient for the restricted
envelopes. It does not identify a limiting coefficient for the purchase
probability gap.

\subsection{How much can earlier signs
add?}\label{how-much-can-earlier-signs-add}

Fix either restricted maximizing pair. Throughout Sections 3.7--3.9 take
\(r=\{\tau\}-1/2\) at the pair currently being evaluated, including when
it is not an F optimizer. Set \(k=\lceil\tau\rceil\), \(s=(k-\tau)h\)
and define \[
 L_n=a b^4\exp(-1+(2vr-v)/t^2).
\] Let \(G_D\) be the largest scaled improvement over all magnitudes
among trees required to use magnitudes up to and including success \(k\)
(or exhaustion). Let \(G_A=W(O_Y-O_A)\) allow every tree. At this
\textbf{same pair}, \[
 G_D=(1+o(1))L_n,\qquad G_D\le G_A\le(\sqrt e+o(1))L_n.
\] Indeed the preceding event with optimal margin is allowed in the
delayed class and its calculation only uses the location estimates,
valid at both pairs. We prove the upper bounds below. For the envelopes
this gives a lower bound with \(L_n\) evaluated at the F optimizer and
an upper bound with \(\sqrt e L_n\) evaluated at the A optimizer. Their
phases need not be identified.

\textbf{Delayed trees.} Under \(x\), subtract \(u\) from each log
increment. The log moment functions are \(\Lambda\) for signs and
\(M(z)=\log(1-x^2+x^2e^{-zh})\) for magnitudes. Write
\(P_k=\Pr_x(\mathrm{Bin}(n,x^2)=k)\). If success \(k\) occurs with \(m\)
readings left, the final log is \(-s\) plus the sum of the remaining
adjusted increments. The old prediction always chooses the negative
state there. For any \(z>0\), \[
 (1-e^{-y})_+\le c(z)e^{zy},\qquad c(z)=z^z/(1+z)^{1+z}.
\] Maximization gives equality at \(y=\log(1+1/z)\). Iterated
conditioning therefore bounds the conditional fractional gain by
\(c(z)\exp(-zs+m\max(M(z),\Lambda(z)))\) even with feedback. Multiply by
the prefix probability and sum. After dividing by \(W P_k\), the weights
are the conditional probabilities \(q_m\) that the last success occurs
at \(n-m\) given exactly \(k\) successes, provided we subtract
\(m\log(1-x^2)\) in the exponent. This follows by appending \(m\)
failures to the prefix. We may choose \(z\) separately for each \(m\).

Take \(\theta=\gamma-(1+o(1))x^2/u\) solving
\(\Lambda(\theta)=M(\theta)\). Existence and this expansion follow by
bracketing at \(\gamma-(1\pm\epsilon)x^2/u\) for fixed small
\(\epsilon>0\), using \(\Lambda'=u(1+o(1))\) there and
\(M=-x^2(1+o(1))\). Thus \((\gamma-\theta)h=1+o(1)\) because
\(x^2 h/u\to1\). Put \(w_m=mx^2\). The correction
\(m(M(\theta)-\log(1-x^2))\) is \(o(1)w_m\). Under \(q\), \[
 \Pr(m\ge j)=\binom{n-j}{k}/\binom nk\le e^{-jk/n}.
\] Since \(k/(nx^2)\to1\), \(k\to\infty\) and \(k/n\to0\), the product
also gives convergence of \(w_m\) to a mean-one exponential law. Hence
the corrected sum on \(w_m\ge1/2-\epsilon\) is at most
\((e^{-1/2+\epsilon}+o(1))c(\theta)e^{-\theta s}\) by the exponential
tail.

On \(w_m<1/2-\epsilon\) use \(z=(1+\xi)\gamma\) for small fixed
\(\xi>0\). Here \(\Lambda(z)=(\xi+\xi^2+o(1))u\gamma>0\) by the earlier
Taylor estimate. Relative to \(c(\gamma)e^{-\gamma s}\) the log bound is
at most \[
 \gamma h[-\xi/2+(1/2-\epsilon)(\xi+\xi^2)+o(1)]+O(1),
\] which tends to minus infinity for sufficiently small \(\xi\). Letting
\(\epsilon\) decrease to zero cancels the factor \(e^{1/2}\) from
\(e^{(\gamma-\theta)s}\). Finally \(P_k\sim(2a/t^2)b^3\sqrt v\) by the
same tilted count estimate with no block removed, and
\(c(\gamma)\sim1/(e\gamma)\). Thus
\(W P_k c(\gamma)e^{-\gamma s}\sim L_n\).

\textbf{All trees.} Use a one-sided kernel instead of the symmetric one
in (5). Set \[
 \lambda=\lambda_0(1-t^2/(2v)-v^{-3/2}),\quad
 z=\lambda-1/2,\quad d_*=\log(1+1/z).
\] Normalize \(k_*(y)=C_*e^{\lambda y}{\bf1}_{y\le d_*}\) so its
exponential moments at \(\pm1/2\) are both one, possible by the choice
of \(d_*\). Then \(F_*=k_* *g\le g\) since convolution preserves both
exponentials. Direct integration gives \[
 g(y)-F_*(y)=
 \begin{cases}
 c(z)e^{\lambda y},&y\le0,\\
 0,&y\ge d_* .
 \end{cases}
\] The intermediate interval will contain no terminal all-magnitude
lattice point. On the full half-line \(y\le d_*\), the same integration
gives \(F_*(y)=e^{y/2}-c(z)e^{\lambda y}\), including the intermediate
interval.

To see \(T_YF_*\le T_ZF_*\), cancel the kernel factor at argument \(s'\)
and compare integrals of \(e^{-\lambda y}K_i(y)\) over \(y\ge s'-d_*\).
If the cutoff exceeds \(C/\sqrt n\) the sign side vanishes. Otherwise
the positive-half-line bound used for (5) loses at most
\(C a_0/\sqrt n\) since \(K_Y\le a_0\) there. Before this loss its lower
bound is \[
 \frac{d^2}{\lambda+1/2}-\frac{x^2}{\lambda-1/2}
 =\frac{2t^2}{n}(1+v^{-3/2}+O(v^{-2})).
\] Here the state errors in the expansions for \(\lambda_0\) and
\(d^2+x^2\) are polynomially small. Both the relative cutoff loss and
the relative error of the sign upper bound in (5) are \(O(\sqrt v/B)\)
plus polynomially small terms. This proves the comparison.

The same induction as in (6) now gives an upper bound \[
 G_A\le W c(z)\sum_{j\ge k}\Pr_x(\mathrm{Bin}(n,x^2)=j)e^{-z(s+(j-k)h)} .
\] Indeed \(d_*=o(h)\) and undoing the geometric weighting subtracts
\(1/2\) from the exponent. The first term dominates since successive
binomial ratios are bounded and \(zh\to\infty\). Finally
\(zh=2v/t^2-1+o(1)\), so the ratio to \(L_n\) is at most
\(e^{1/2}+o(1)\). We sharpen this preliminary bound next.

\subsection{Removing the time lost in the kernel
bound}\label{removing-the-time-lost-in-the-kernel-bound}

\textbf{Proposition.} At either restricted maximizing pair, in the
regime of Section 3.7, \[
 G_A=(1+o(1))L_n .
\] Thus earlier signs add \(o(L_n)\) at that pair. This is a statement
about the value, not uniqueness of the strategy.

\textbf{Payoff coordinates.} Work under \(x\) and write \(\pi=x^2\). Let
\(j\) be the number of magnitude successes already observed and \(R\)
the sum of the sign increments \(U_Z-u\) already observed. With \(m\)
readings left, the current log ratio plus \(mu\) is \(y=(k-j)h-s+R\).
Under \(Y\), \(y\) stays fixed or drops by \(h\) with probability
\(\pi\) of the drop. Under \(Z\) it changes by \(D=U_Z-u\). Denote these
expectation operators by \(P_Y,P_Z\). The terminal payoff
\(f(y)=(1-e^{-y})_+\) has expectation one minus overlap. Write
\(f_*(y)=1-e^{-y/2}F_*(y)\) and \(V_m=P_Y^m f_*\). By Section 3.7, \[
 f_*\ge f,\qquad V_m\ge P_Z V_{m-1}.
\] Indeed conjugation by the factor \(e^{-y/2}\) converts the geometric
weights to the \(x\) law, with a common translation by \(-u\) for the
adjusted increments. In particular \(f_*(y)=c(z)e^{zy}\) for \(y\le0\)
and \(f_*=f\) for \(y\ge d_*\). We retain the kernel exponent \(z\) of
Section 3.7.

\textbf{A strict margin before success \(k\).} Fix \(0<\epsilon<1/8\),
put \(\delta_0=\epsilon/4\) and suppose \(|R|\le\delta_0 h\),
\(r_0=k-j\ge1\). Let \(p_i\) denote the probability of \(i\) successes
in \(m-1\) magnitudes, zero outside the range. Then \[
 V_m-P_Z V_{m-1}\ge c_0\pi h\,p_{r_0-1}
\] for some \(c_0>0\) and \(m\ge1\). Commute the expectation operators
and retain just the term with \(r_0-1\) successes in
\(P_Y^{m-1}(P_Y-P_Z)f_*\). All other terms are nonnegative. At the
retained argument \(w=h-s+R\), both \(w\) and \(w+D\) exceed \(d_*\)
eventually since \(D=o(h)\) uniformly. Dropping the nonnegative success
payoff under \(Y\), the difference is at least \[
 e^{-w}(e^u-1)-\pi(1-e^{-w})\ge c_0\pi h,
\] using \(E_x e^{-D}=e^u\), \(u/(\pi h)\to1\) and
\(w/h\le 1/2+\delta_0+o(1)\).

\textbf{Short continuations.} Set
\(M=\lfloor(1/2-\epsilon)/\pi\rfloor\). At \(j=k\), \(m<M\) and
\(|R|\le\delta_0 h\), every continuation has expected payoff at most \[
 \eta_n (1-\pi)^m c(z)e^{z(R-s)},\qquad \eta_n=o(1).
\] Indeed use the exponential majorant of Section 3.7 with exponent
\((1+\epsilon)\gamma\). The log ratio to the expression without
\(\eta_n\) is bounded above by \[
 \gamma h\big[-\epsilon(1/2-\delta_0)
 +(1/2-\epsilon)(\epsilon+\epsilon^2)+o(1)\big]+O(1).
\] The coefficient is strictly negative. Here \(z=\gamma+O(1/h)\) and
\(-m\log(1-\pi)=O(1)\). Choose \(\eta_n\) uniformly and less than one
eventually.

\textbf{Subtracting a correction.} Let \(H_m(r_0)\) be the probability
of exactly \(r_0\ge1\) successes in \(m\) magnitudes with the last
success in the final \(M\) slots (all slots if \(m<M\)). Define
\(H_m(0)=(1-\pi)^m{\bf1}_{m<M}\). For \(r_0\ge1\), \[
 H_m(r_0)=(1-\pi)H_{m-1}(r_0)+\pi H_{m-1}(r_0-1).
\] This uses the strict cutoff because a success now leaves \(m-1\)
slots. Also \[
 H_{m-1}(r_0-1)\le p_{r_0-1},\qquad
 H_{m-1}(r_0)\le M\pi p_{r_0-1}/(1-\pi).
\] For the latter bound mark one success in the last \(M\) positions and
use the union bound: each marked position contributes at most
\(\pi p_{r_0-1}/(1-\pi)\) by deleting it.

Put \(\chi(R)=(1-(R/(\delta_0 h))^2)_+^3\) and \[
 A(R)=(1-\eta_n)c(z)e^{z(R-s)}\chi(R).
\] We claim that up to and including the first visit to \(j=k\) an upper
bound on the optimal continuation payoff is \[
 V_m(y)-A(R)H_m(k-j).
\] At \(j=k\) this follows from the short continuation estimate since
\(V_m\) includes the no-success term \((1-\pi)^m c(z)e^{z(R-s)}\) on the
support. Elsewhere at that boundary the correction is zero. At
exhaustion before \(k\) it also vanishes.

For backward induction the \(Y\) step is equality for the bounding
functions. For the \(Z\) step the amount to cover is \[
 \pi A(R)H_{m-1}(r_0-1)
 +[(1-\pi)A(R)-E_x A(R+D)]H_{m-1}(r_0).
\] Outside the support this is nonpositive. Globally, for \(i=0,1,2\),
\[
 \|A^{(i)}\|_\infty\le C_\epsilon h^{1-i}(1+v)^2 e^{-c_1v}
\] for some \(c_1>0\), by \(zh\asymp v\) and the support restriction.
Since \(|E_x D|=O(\pi h)\) and \(E_x D^2=O(\pi h^2)\), Taylor's
inequality gives \(|E_x A(R+D)-A(R)|=o(\pi h)\). The two probability
bounds and \(M\pi=O(1)\) make the amount to cover \(o(\pi h)p_{r_0-1}\).
The strict margin absorbs it, also when the binomial mass is zero. This
proves the claim for arbitrary feedback.

\textbf{Initial value.} At \(R=j=0\) the correction removes a fraction
\(1-\eta_n\) of the first kernel term for precisely those paths whose
last success leaves fewer than \(M\) slots. The higher terms remain
negligible. Consequently \[
 \limsup G_A/L_n\le \sqrt e\,\lim_{n\to\infty}
 \frac{\binom{n-M}{k}}{\binom nk}
 =\sqrt e\,e^{-1/2+\epsilon}=e^\epsilon .
\] Let \(\epsilon\) decrease to zero and apply the delayed lower bound.
This proves the proposition. Writing \(L_n^F,L_n^A\) for the two
evaluations, we obtain \[
 (1-o(1))L_n^F\le S_A(l)-S_F(l)\le(1+o(1))L_n^A .
\] A common phase, especially near a tie between cells, is not assumed.

\subsection{A quantitative bound using the remaining
time}\label{a-quantitative-bound-using-the-remaining-time}

\textbf{Proposition.} Write \(\omega(v)=\sqrt{\log(v)/v}\). Uniformly on
the pair set \(\mathcal R_n\) specified in Theorem 3 below (in
particular at either restricted maximizing pair), \[
 1-O(\omega(v))\ \le\ G_D/L_n\ \le\ G_A/L_n\
 \le\ 1+O(v^{-1/2}).
\] The two errors are one-sided estimates. They do not identify an
optimal second-order term. The upper bound uses a different weight for
each possible number of remaining readings. In particular it does not
substitute a vanishing \(\epsilon\) into a bound with an uncontrolled
\(\epsilon\)-dependent constant.

\textbf{Scales and conditioning.} Use the notation of Sections 3.6--3.8.
A polynomial error below means \(O(n^{-\nu})\) for some \(\nu>0\), with
the exponent allowed to decrease. From the pair restrictions,
\(v\asymp N\), \(s/h=1/2+O(1/v)\) and \(\pi=x^2\). The log expansions,
the moment estimates of Section 3.6 and the scalar root equation give,
with polynomial errors denoted by \(\varepsilon_n\), \[
 \frac{u}{\pi h}=1+O(\varepsilon_n),\quad
 \gamma h=2v/t^2+O(\varepsilon_n),\quad
 zh=\gamma h-1+O(v^{-1/2}).
\] Indeed \(u\sim d^2-x^2\), \(h\sim 2(d-x)/x\) with polynomial relative
precision, and the relative Taylor errors at \(2u/\sigma^2\) are
\(O(1/(nu)+\sqrt v/B)\) in the root and tilted drift estimates. The
\(v^{-3/2}\) adjustment in \(\lambda\) accounts for the last displayed
error. Uniformly for \(0\le a'\le1/2\), \[
 \Lambda((1+a')\gamma)=u\gamma[a'+(a')^2+O(\varepsilon_n)].
\] The shifted sign increment is independent of earlier outcomes
conditional on choosing a sign and the state \(x\). For any exponent
\(\alpha'>0\), the exponential moment of the sum of \(m\) adjusted
increments is at most \(\exp(m\max\{M(\alpha'),\Lambda(\alpha')\})\) by
repeated conditional expectation. Here \(M(\cdot)\) is the magnitude log
moment from Section 3.7. The future choices themselves need not be
independent.

\textbf{Boundary weights.} Let \(M_1=\lceil1/(2\pi)\rceil\), where
\(\pi\) is the success probability. At \(j=k\) with \(m<M_1\) and
\(|R|\le h/v\), put \(a'=1/2-m\pi\) and \(\alpha'=(1+a')\gamma\).
Relative to \((1-\pi)^m c(z)e^{z(R-s)}\), the exponential majorant of
the conditional payoff has log ratio at most \[
 \begin{aligned}
 &\log(c(\alpha')/c(z))+(\alpha'-z)(R-s)\\
 &\qquad +m\big[\max\{M(\alpha'),\Lambda(\alpha')\}-\log(1-\pi)\big]\\
 &\le O(1)+\gamma h\left[-a'/2+(1/2-a')(a'+(a')^2)\right]\\
 &=O(1)-\gamma h\left[(a')^2/2+(a')^3\right].
 \end{aligned}
\] The errors are uniform since \(m\pi\le1/2\), \(M(\alpha')\le0\) and
the support radius and phase error cost only \(O(1)\) in the exponent.
Choose constants \(C_1\ge1,c_1>0\) so that the ratio is at most
\(C_1\exp(-c_1v(a')^2)\). Set \[
 w_m=[1-C_1\exp(-c_1v(1/2-m\pi)^2)]_+\quad(m<M_1),
 \qquad w_m=0\quad(m\ge M_1).
\] Where \(w_m=0\) we simply use \(V_m\). Elsewhere the boundary
estimate permits removal of the fraction \(w_m\) of the no-success term
of \(V_m\).

\textbf{Propagation through arbitrary choices.} In Section 3.8 replace
\(H_m(r_0)\) for \(r_0>0\) by the expected weight \(w_d\) on exactly
\(r_0\) successes, where \(d\) is the number of slots following the last
success. Put \(H_m(0)=(1-\pi)^m w_m\). Conditioning on the first reading
leaves the same two-term recursion: for a first success with no more
successes, its weight is precisely \(w_{m-1}\). The two domination
inequalities still hold with \(M_1\) since \(0\le w_d\le1\) and
\(w_d=0\) for \(d\ge M_1\).

Use \(A(R)=c(z)e^{z(R-s)}(1-(vR/h)^2)_+^3\). The first two derivatives
extend continuously at the cutoff. For \(i=0,1,2\) their bounds,
including the function for \(i=0\), are \(C h^{1-i}(1+v)^2 e^{-c_2v}\)
for fixed \(c_2>0\), since \(zh/v=O(1)\) and \(zs\asymp v\). The strict
margin of Section 3.8 holds on the smaller support with a fixed positive
constant. The same Taylor estimate therefore absorbs the charge,
including at histories with \(p_{r_0-1}=0\), where both weighted masses
vanish. This proves the corrected bound for either next action. In
particular the charge in Section 3.8 is bounded above by \[
 C\pi h(1+v)^2 e^{-c_2v}
 \left(1+\frac{M_1\pi}{1-\pi}\right)p_{r_0-1}.
\] Here the expected first-order term uses the signed mean \(E_x D\),
while the remainder uses \(E_x D^2\). Bounding the former by \(E_x|D|\)
instead would not give this estimate. The products of operators used in
the comparison are fixed auxiliary operators. No interchange of
history-dependent choices has been made.

\textbf{Initial value.} Conditional on exactly \(k\) successes in \(n\)
magnitudes let \(q_m\) be the probability of \(m\) trailing failures.
Then \(q_m\le k/n=O(\pi)\) by the ratio of successive binomial
coefficients. Also \[
 \sum_{m\ge M_1}q_m=\frac{\binom{n-M_1}{k}}{\binom nk}
 =e^{-1/2}(1+O(\varepsilon_n)).
\] Indeed the log product is \(-M_1 k/n+O(M_1(k/n)^2+M_1^2 k/n^2)\),
with \(k/(n\pi)=1+O(\varepsilon_n)\), \(\pi\) and \(1/k\) polynomially
small. The remaining fraction below the cutoff is bounded by \[
 \sum_{m<M_1}q_m(1-w_m)
 \le C\pi\sum_{m<M_1}e^{-c_1v(1/2-m\pi)^2}
 =O(\pi+v^{-1/2})
\] by monotone integral comparison. The first kernel term divided by
\(L_n\) is \(\sqrt e(1+O(v^{-1/2}))\): use
\((\gamma-z)s=1/2+O(v^{-1/2})\), \(c(z)/c(\gamma)=1+O(1/v)\) and the
tilted count estimate. To track its precision, the count is within
\(O(v+1)\) of the tilted mean, the variance is of order \(b^{-2}\) and
Stirling's relative error at that distance is \(O(b^2(1+v)^2)\) in
addition to the polynomial errors in the parameters. Later terms
contribute a relative \(O(e^{-zh})\). This proves the upper rate.

\textbf{Lower rate.} Use the event of Section 3.6 with \(\beta=t^2/2\)
and reserve \(m_+=\lfloor(1/2+K_1\omega(v))/\pi\rfloor\) readings, for a
sufficiently large fixed \(K_1\). Put
\(m_-=\lfloor(1/2-K_1\omega(v))/\pi\rfloor\). Under the first-hit tilt
the drift is \(u(1+O(\varepsilon_n))\), so the mean sums at these times
lie on opposite sides of the target by at least \(K_1h\omega(v)/2\)
eventually. The chance of a hit by \(m_-\) or no hit by \(m_+\) is at
most \(2\exp(-c K_1^2 v\omega(v)^2)\). In detail, the centered tilted
increments have range at most \(C/\sqrt n\), hence log moments bounded
by \(C'\theta^2/n\) (integrate the variance under an additional tilt
twice). Stopping the resulting nonnegative exponential supermartingale
at the first centered excursion of size \(d\) or \(m_+\) and optimizing
\(\theta\) gives an upper bound \(\exp(-c n d^2/m_+)\) for each
direction. Use \(n h^2/m_+\asymp v\).

Choose \(K_1\) so the exceptional probability is \(O(v^{-2})\). On the
retained hits the likelihood correction for overshoot has polynomial
relative error and the conditional probability of no further magnitude
success is at least \(1-(m_+-m_-)\pi=1-O(\omega(v))\). Removing the
\(m_+\) observations from the prefix changes the affinity by a relative
\(O(b^2v)\) and the tilted count estimate retains polynomial accuracy.
The prefix probability, likelihood factor and payoff in Section 3.6
therefore yield the lower rate. This completes the proof.

\section{A single interval and its
endpoints}\label{a-single-interval-and-its-endpoints}

Put \(T(l)=\max(E(l),P(l))\). Choose a fixed upper bound \(M\) on \(l\)
large enough for localization, with \(M>2K+1\) and only the endpoint
active at \(M\). The derivative of an individual scaled pair line with
respect to \(l\) is \(w(1-e(x)-e(d))\). Multiplying by \(B\), active
slopes within \(S_i\) tend uniformly to \(H\), those within \(E\) to
\(G\), and the endpoint gives \(BL\). These bounds apply to all secants
by testing the maximizing lines at both ends. Hence \(S_i-T\) strictly
decreases on \([0,M]\). No differentiability at a switch is needed.

For either menu all positive prices have unique optima. Indeed
\(J_i(0)=L\), and the envelope is strictly decreasing in \(p\). At a
crossing \(J_i(p)=C<L\) an active line has slope magnitude greater than
\(C\): this is immediate at the endpoint, and otherwise \(BC\to K\)
while the scaled magnitude tends to \(H\) or \(G\). The active line
excludes smaller \(p\) in the regret formula, and \(pC\) excludes larger
ones. For \(C\le J_i(1)\) the same slope argument gives \(p=1\). For
\(C\ge L\) use \(p=0\). As \(J_A\ge J_F\), demand is ordered. At any
fixed \(0<C<1/2\), eventually \(p_i=1-C/L\) by localization. For
\(C\ge1/2\) both choices are zero.

\textbf{Which common branch is reached first?} Denote the unique edge
and endpoint crossing by \(l_c\), so \(E(l_c)=P(l_c)\). It exists since
the endpoint has the larger slope and \(P(0)=0<E(0)\), and
\(l_c=2K+O(B^{-1})\). For the edge line \(E_X\) at \(d=1\) the exact
identity \[
 (1+X/B)(E_X(l)-P(l))=f(X)-P(l)+X[e(1)-(X/B)^{2n}]
\] follows by substitution, with \(f\) evaluated at the same \(l\). The
final term is uniformly smaller than every inverse power of \(n\) on
\(I\). Maximizing the right side at \(l_c\) gives zero, since the
factors on the left are positive and equality is attained. Hence
\(f(z)=P(l_c)+o(m(b))\) there. Retaining the finite peak in Section 3
now gives \[
 E(l_c)-S_i(l_c)=(1+o(1))m(b)>0,\qquad i=A,F .
\] The precision matters when \(m(b)\) is much smaller than \(B^{-2}\).
Separate first-order expansions of the two heights would not settle
their ordering then.

\textbf{Exact test.} If \(S_A(0)\le E(0)\), both menus always use the
common envelope. Otherwise there is exactly one \(l_*\in(0,M)\) with
\(S_A(l_*)=T(l_*)\). By the preceding identity \(l_*<l_c\) and \(T=E\)
up to \(l_*\). In fact the secant of \(E-S_A\) gives
\(l_c-l_*=(1+o(1))Bm(b)/(G-H)\). The two scaled envelopes differ
strictly for \(0\le l<l_*\) and coincide thereafter. The strict price
set has endpoints \[
 C_-=\max\{S_F(0),E(0)\}/B,\qquad C_+=T(l_*)/B .
\] At and below the first price both probabilities equal one. Between
the prices the fixed crossing has \(l<l_*\) and the adaptive choice
either crosses at a smaller \(l\) or saturates at \(p=1\). At and above
the upper price both use the same crossing or both abstain. This proves
the claimed open interval, including both boundary conventions.

The scaled envelope discrepancy is at most \(S_A-S_F=O(D_n)\) by (7)
wherever it is positive. The scaled envelope as a function of \(p\) has
absolute secant slopes bounded below by \(H/2\) eventually. Applying
this to the F crossing and A choice proves the uniform probability
bound, also when A saturates.

Finally \[
 B(S_A(l)-E(l))=Q_n-tl/2+O(R_n).
\] When \(|Q_n|\gg R_n\) in the sense of diverging ratio, the negative
case follows at once. In the positive case the edge is reached first, so
\(l_*=2Q_n/t+O(R_n)\). Also \(B(S_F(0)-E(0))=Q_n+O(R_n)\). Explicitly,
in this case \(BC_-=S_F(0)\) and \[
 B^2(C_+-C_-)=(H+o(1))l_*+B[S_A(0)-S_F(0)].
\] The last term is \(O(BD_n)=o(R_n)\) since \(D_n=o(b^2 n^{-\kappa})\)
by the scalar root equation. This proves Theorem 1.

\subsection{Transfer to prices, including
saturation}\label{transfer-to-prices-including-saturation}

\textbf{Theorem 2.} Whenever the strict interval is nonempty, for all
\(C_-<C<C_+\) and all sufficiently large horizons, \[
 p_A(C)-p_F(C)\asymp
 \min\{D_n,\ B(C-C_-),\ B(C_+-C)\}. \tag{8}
\] Both constants may depend on the sensitivity sequence, but are
uniform in price. For the upper bound use (7) and the secant estimate
above. Also the gap is at most \(1-p_F(C)\) and at most
\(p_A(C)-p_A(C_+)\). Both inverse curves are Lipschitz with constant at
most \(2B/H\) on the closed interval, by the same secant bound and
clipping at one. Since \(p_F(C_-)=1\), these inequalities give the two
distance terms.

For the lower bound, let \(l_F=B(1-p_F)\) and \(l_A=B(1-p_A)\). In the
open interval \(0\le l_A<l_F<l_*\). Write \(U_F=\max(S_F,T)\). Then
\(BC=U_F(l_F)\) and \(BC_+=T(l_*)\). Since the ratio of secant slopes of
\(S_A\) to those of \(T\) on the same interval is bounded above by a
fixed \(\theta<1\) by \(H<G\), \[
 S_A(l_F)-T(l_F)\ge(1-\theta)[T(l_*)-T(l_F)]
 \ge (1-\theta)B(C_+-C).
\] Also \(S_A(l_F)-S_F(l_F)\ge cD_n\). If \(l_A>0\), subtract
\(S_A(l_A)=BC\) from \(S_A(l_F)\) and take the smaller of these bounds.
The slope of \(S_A\) is at most \(2H/B\), so the result follows after
division by \(2H\).

If \(l_A=0\), the probability gap is \(l_F/B\). When \(l_F\ge K\), this
dominates \(D_n\) on horizons with a strict interval. Indeed
\(S_A(0)>E(0)\) implies \(Bm(b)\le tK+O(B^{-1}+Bb^2n^{-\kappa})\) and
\(m(b)\asymp b^2N\), so \(Bb^2N=O(1)\) and \(BD_n=o(1)\). When
\(l_F<K\), \(P\) is below \(E\) throughout \([0,l_F]\) since
\(P\le K/2\) and \(E=K+O(1/B)\). Hence \[
 B(C-C_-)=U_F(l_F)-U_F(0)\le 2G l_F/B .
\] These alternatives prove (8). In particular for \(b=n^{-\alpha}\)
with \(1/6<\alpha<1/2\), on any closed fractional subinterval of the
strict interval away from its ends, (8) gives order \(D_n\) because
\(B(C_+-C_-)\asymp1/B\).

\subsection{Reoptimizing across cells and transferring the leading
term}\label{reoptimizing-across-cells-and-transferring-the-leading-term}

\textbf{Theorem 3 (a binomial variational formula).} Put
\(d_n=b^4\exp(-v_b/t^2)\asymp D_n\). Use the following compact subset
\(\mathcal R_n\) of the small-state domain: \[
 \max(|X-t|,|D-t|,|v-v_b|)\le n^{-\kappa/4},
 \qquad |v(\{\tau\}-1/2)|\le1 .
\] It excludes integer thresholds eventually. For each pair in this set
let \(Y_l\) denote its scaled all-magnitude line and keep the pair's own
\(L_n\) from Section 3.7. Define \[
 \Delta_n(l)=\max_{\mathcal R_n}\big\{L_n-[S_F(l)-Y_l]\big\}.
\] Uniformly for bounded nonnegative \(l\), \[
 S_F(l)=\max_{\mathcal R_n}Y_l,\qquad
 S_A(l)-S_F(l)=\Delta_n(l)+o(d_n),\qquad
 \Delta_n(l)\asymp d_n.
\] All optimizations on the right are over two real variables. With
\(j=\lfloor\tau\rfloor\), the overlap in \(Y_l\) is exactly \[
 \Pr_{d^2}(\mathrm{Bin}(n,d^2)\le j)+
 \Pr_{x^2}(\mathrm{Bin}(n,x^2)>j).
\] Here the subscript denotes the success parameter. No feedback
recursion is needed. The fixed deficit must be retained to additive
precision \(o(d_n)\) for a leading-term evaluation. The coarse smooth
expansion alone does not provide that precision.

\textbf{Proof.} Sections 3.1 and 3.4 place every restricted optimizer in
this set, and Section 3.5 gives the first equality by feasibility and
purity. The same-pair result of Section 3.8 holds uniformly on
\(\mathcal R_n\). To check the extension, the state errors are
polynomially small, \(v=v_b+o(1)\) with polynomial precision, and
\(s/h=1/2+O(1/v)\). In particular \(\log A_n=-v/2+O(v/B^2+v^2/n)\),
\(nh^2q(1-q)\sim4v\), and the tilted mean log is \(O(nh^3q)=O(hv)\) by
the centered hyperbolic sine identity. Thus the prefix count argument
and the exponential moment estimates of Section 3.6 are uniform. The
kernel, strict margin and short-continuation estimates of Sections 3.7
and 3.8 use only these scales and the phase bound. For fixed
\(\epsilon\) their upper limit is uniform, after which \(\epsilon\) can
decrease to zero. No fixed-list purity at a nonmaximizing pair is
required: the improvement here is measured from \(Y_l\).

Consequently every adaptive line optimized over trees on this set is
\(Y_l+L_n+o(d_n)\) with a uniform remainder. Taking maxima costs at most
the supremum error. Since \(L_n/d_n\) is bounded above and away from
zero there, testing a fixed maximizing pair gives the lower bound. This
proves the claims even when the maximizing cell changes. More precisely
Section 3.9 and the same maximum comparison give \[
 -C d_n\omega(v_b)\le S_A(l)-S_F(l)-\Delta_n(l)
 \le C d_n/\sqrt{v_b}.
\] In the absolute price approximation below one may use
\(O(d_n\omega(v_b))\) for the error: the small-branch slopes in \(l/B\)
differ from \(H\) by \(O(b\sqrt N+B^{-1})\) by the location bounds, the
positive part and clipping are Lipschitz, and the positive excess is
\(O(d_n)\).

\textbf{Screening and ties.} For example, \(K_0=2a\exp(-1+2/t^2)\)
satisfies \(L_n\le K_0d_n\) eventually. Candidates with deficit greater
than \(K_0d_n\) can be discarded in the corrected maximum. If all
remaining candidates have \(vr\) within \(o(1)\) of the fixed
maximizer's value, \(\Delta_n\sim L_n^F\). More generally, if the
retained set splits into two groups on each of which \(L_n\) varies by
\(o(d_n)\), let their representative gains be \(L_1,L_2\) and their
minimum deficits be \(0,g\) (infima suffice). Then \[
 \Delta_n=\max(L_1,L_2-g)+o(d_n).
\] The general maximum needs neither this grouping nor a separation
assumption.

\textbf{Prices.} Inside the strict interval let \(l_F\) be the fixed
crossing and \(l_*\) the exact upper intersection of Section 4. Set \[
 R_T=T(l_*)-T(l_F)-H(l_*-l_F)/B .
\] Then uniformly throughout that open interval, \[
 \boxed{\quad p_A-p_F=(1+o(1))
 \min\left\{\frac{l_F}{B},\frac{\Delta_n(l_F)}H,\frac{R_T}H\right\}.\quad}
\] Indeed the excess \(S_A(l_F)-BC\) is the smaller of the restricted
gap and \(S_A(l_F)-T(l_F)\). The latter equals \(R_T+o((l_*-l_F)/B)\) by
the uniform secant estimate. Since the common branch has slopes at least
\((G-o(1))/B\) and \(G>H\), this error is relative even arbitrarily
close to the upper endpoint. If \(l_A>0\), the excess equals
\((H+o(1))(l_F-l_A)/B\). If \(l_A=0\), it is at least \((H-o(1))l_F/B\)
and the gap equals \(l_F/B\). Taking the minimum proves the formula.

This relative statement uses the exact endpoint. For a version needing
no adaptive input, put \[
 \widehat g(C)=\min\left\{\frac{l_F}{B},
 \frac{[\Delta_n(l_F)-(T(l_F)-S_F(l_F))_+]_+}{H}\right\}
\] when \(0<l_F\le M\), and zero otherwise. Then uniformly in price, \[
 p_A(C)-p_F(C)=\widehat g(C)+o(d_n).
\] Indeed in the open interval the positive part approximates the excess
to \(o(d_n)\), and clipping is Lipschitz. Outside it, a fixed crossing
in this range with positive \(l_F\) is shared, so \(S_A(l_F)\le BC\) and
the positive part is \(o(d_n)\). The remaining prices have zero gap.
This absolute approximation need not decide strict positivity within an
\(o(d_n)\) error band.

\textbf{Quantitative transfer without an adaptive endpoint.} Write
\(\omega_b=\omega(v_b)\) and \(\zeta_b=v_b^{-1/2}\). There is a constant
\(K_1>0\) independent of price such that, for all sufficiently large
\(n\), \[
 -K_1d_n\omega_b \le p_A-p_F-\widehat g(C)
 \le K_1d_n\zeta_b .
\] In particular the two rates need not be merged when reporting the
uncertainty. We give a more local bound that preserves both zero and
saturation.

First, on the common compact set of Theorem 3 denote the all-magnitude
line by \(Y_l(\xi)\) at pair \(\xi\). The adaptive line is exactly
\(Y_l(\xi)+G_A(\xi)\) because the overlap penalty is independent of
\(l\). The two maxima to compare are those of \(Y_l+G_A\) and
\(Y_l+L_n\). The first is \(S_A\) by localization of its optimizers, and
the second is \(S_F+\Delta_n\). Evaluate the first objective at a
maximizer of the second for the lower estimate, and reverse the roles
for the upper estimate. Since \(L_n\asymp d_n\) and \(v/v_b\to1\)
uniformly there, Section 3.9 gives \[
 (1-K_2\omega_b)\Delta_n\le S_A-S_F
 \le (1+K_2\zeta_b)\Delta_n
\] with a fixed \(K_2\), using \(\Delta_n\gtrsim d_n\). This step needs
neither a common maximizing pair nor a lower bound on the separation of
competing maxima.

The constant can change on passing to relative errors. For example, take
two abstract lines at one argument with baseline values \((0,-1)\),
approximate gains \((1,2)\) and actual gains \((1,9/4)\). The predicted
increase of the maximum is \(1\) and the actual increase is \(5/4\). A
relative perturbation of at most \(1/8\) per gain thus gives \(1/4\)
relative to the predicted increase. This algebraic example illustrates
why we first bound the absolute error.

For \(0<l_F\le M\) put \(q_F=l_F/B\), \(J=[T(l_F)-S_F(l_F)]_+\) and \[
 \mathcal P(D,h')=\min\{q_F,[D-J]_+/h'\},\qquad h'>0 .
\] With \(\delta=K_3(b\sqrt N+B^{-1})\) and sufficiently large fixed
\(K_3\) we have \[
 \mathcal P((1-K_2\omega_b)\Delta_n,H+\delta)
 \le p_A-p_F\le
 \mathcal P((1+K_2\zeta_b)\Delta_n,H-\delta),
\] where \(\Delta_n\) is evaluated at \(l_F\). Indeed, in \(q=l/B\)
coordinates every active small line has slope
\(W(1-e(x)-e(d))=H+O(b\sqrt N+B^{-1})\) by Section 3. Testing active
lines at opposite ends gives the same bounds for all secants. The exact
positive excess at the fixed crossing is \[
 [S_A(l_F)-BC]_+=[S_A(l_F)-S_F(l_F)-J]_+ .
\] When this is zero, the two choices coincide. Otherwise \(S_A>T\) from
zero through \(l_F\) by strict decrease of their difference. An interior
adaptive crossing converts the excess to the probability gap by division
by a secant slope. At saturation the excess is at least
\((H-\delta)q_F\) and the gap is exactly \(q_F\). This proves both
inequalities. For \(l_F=0\) or \(l_F>M\) both gaps (actual and
predicted) vanish by ordering or localization. Since
\(\widehat g=\mathcal P(\Delta_n,H)\) on the indicated range, clipping
is nonexpansive and \(\delta=o(\zeta_b)\), the claimed additive bounds
follow. In particular \(J\ge(1+K_2\zeta_b)\Delta_n\) forces agreement,
whereas \(J<(1-K_2\omega_b)\Delta_n\) forces a strict gap for
\(0<l_F\le M\). These criteria are asymptotic, with no calibrated
finite-sample constants.

\subsection{A price formula valid up to both
boundaries}\label{a-price-formula-valid-up-to-both-boundaries}

\textbf{Proposition.} On every subsequence with a nonempty strict
interval write \(y=BC\), \(y_\pm=BC_\pm\), \(s=S_F(0)\) and
\(e_0=E(0)\). Let \(q_f\) be the inverse of the small fixed branch
alone, \(S_F(Bq_f)=y\). It may exceed the actual fixed nonpurchase
probability. Uniformly for \(y_-<y<y_+\), \[
 \begin{aligned}
 p_A-p_F=(1+o(1))\min\Big\{&
 \frac{y-s}{H},\ \frac{y-e_0}{G},\
 \frac{\Delta_n(Bq_f)}{H},\\
 &\left(\frac1H-\frac1G\right)(y_+-y)\Big\}.
 \end{aligned}
\] In particular for \(y_+-y=o(\min(d_n,y_+-y_-))\) the last term gives
the equivalent. At the lower end under the corresponding distance
condition one takes the smaller of the first two terms. The coefficient
at the lower end can depend on a near tie at zero. The exact upper
endpoint is needed when the distance to it is very small.

\textbf{Proof.} Use \(q=l/B\) throughout and put \(q_*=l_*/B\). The edge
inverse \(q_e\) at \(y\) lies below \(q_*\) since \(l_*<l_c\). The fixed
small inverse exists on the range of interest: at \(q_*\) its shortfall
from \(y_+\) is \(O(d_n)\), so extending the branch by \(O(d_n)\) in
\(q\) suffices, with \(Bd_n=o(1)\) and \(l_*<l_c=2K+o(1)\). For analysis
only, extend \(S_A(Bq)\) to negative \(q\) by the line of slope \(H\)
through its value at zero. Denote its inverse by \(q_a\). The exact
nonpurchase probabilities are \(\min(q_f,q_e)\) and \(\max(0,q_a)\),
respectively. In particular \[
 p_A-p_F=\min\{q_f,q_e,q_f-q_a,q_e-q_a\}.
\] The first two equivalents follow from the uniform secant slopes. For
the third, the adaptive increment from \(q_a\) to \(q_f\) equals
\(S_A(Bq_f)-S_F(Bq_f)\). Theorem 3 applies at that same argument even
across a change of maximizing cell. For the fourth, subtract the two
inverse increments from \(y\) to \(y_+\). Their difference equals \[
 (y_+-y)\left(\frac{1}{H+o(1)}-\frac{1}{G+o(1)}\right).
\] The strict separation \(G>H\) preserves relative accuracy. All errors
are relative before taking the minimum, so no lower bound on the
distance to either endpoint is required. More explicitly, let
\(\rho<1/2\) bound the relative deviations of the two small-branch
secant slopes from \(H\) and of the edge slopes from \(G\) in the \(q\)
coordinate, as well as the relative error of the restricted gap against
\(\Delta_n\). Enlarge \(\rho\) to bound the absolute slope errors
divided by \((G-H)/2\). We may take \(\rho=o(1)\), including at a change
of active pair. For the fourth term with actual slopes \(h,g\), the
multiplier is \((g-h)HG/((G-H)hg)\). All four multipliers, hence the
multiplier of their minimum, belong to \[
 \left[\frac{1-\rho}{(1+\rho)^2},\frac{1+\rho}{(1-\rho)^2}\right].
\] This also proves the scale estimate (8) directly, since
\(y_-=\max(s,e_0)\).

\textbf{Rate with the exact upper endpoint.} Let \(g_4\) be the minimum
of the four displayed terms in this proposition. Then uniformly in the
open interval, \[
 1-O(\omega_b)\le (p_A-p_F)/g_4\le 1+O(\zeta_b).
\] Indeed the edge slopes in \(q\) equal \(G+O(B^{-1})\) by the edge
location in Section 3. The first, second and fourth multipliers thus
differ from one by \(O(b\sqrt N+B^{-1})\), using \(G-H>0\) for the
fourth. The third multiplier is \((S_A(Bq_f)-S_F(Bq_f))/\Delta_n(Bq_f)\)
times \(H\) divided by the small adaptive secant slope, with the same
slope bounds on the extended part. Apply the two one-sided estimates of
Section 4.2 and take the minimum. This argument retains relative
precision even if the interval shrinks faster than \(d_n\). Replacing
\(y_+\) by an additive approximation would not justify the same
conclusion.

\textbf{Triangular profile at onset.} When \(s\le e_0<S_A(0)\), the edge
dominates the fixed small branch throughout the interval. With
\(w=y_+-y_-\) and \(u=(y-y_-)/w\) one has \[
 \frac{p_A-p_F}{w}=(1+o(1))
 \min\left\{\frac{u}{G},(1-u)\left(\frac1H-\frac1G\right)\right\}.
\] Indeed \(q_f\ge q_e\), and the exact minimum reduces to \(q_e\) and
\(q_e-q_a\). Uniform relative accuracy holds for \(0<u<1\) and both
endpoints have zero gap. The unique peak is at \(y=S_A(0)\): before this
price only the edge inverse increases, and afterwards the adaptive
inverse increases faster than the edge inverse. Its fractional location
tends to \(1-H/G\), and its height is asymptotic to \(w(G-H)/G^2\).
Moreover \[
 w=(1+o(1))\frac{G}{G-H}\,[S_A(0)-E(0)] .
\] This follows by taking secants up to \(q_*\). No replacement of the
small positive bracket by an additive approximation is required.
Numerically the limiting peak fraction is \(0.64606847\) and the
limiting height divided by \(w\) is \(1.11042611\). The rational bounds
in the accompanying check use the alternating series for the normal
density and its integral at the two bracketing points for \(t\), then
\(K=t^2\phi(t)\).

\textbf{Attainability of the narrow regime.} For any prescribed
\(0<\theta_n\le1\), one can choose sensitivities
\(b_n\sim c_*n^{-1/6}N^{-1/3}\) satisfying \[
 S_A(0)-E(0)=\theta_n[S_A(0)-S_F(0)].
\] For fixed \(n\) the difference of the two sides varies continuously
in \(b\) on the interval between the critical scale with coefficients
\(c_*/2\) and \(2c_*\). Indeed in scaled coordinates the domains are
fixed there for large \(n\), and the finite sensor and decision trees
give a finite maximum of continuous objectives, followed by compact
maximization. At the smaller coefficient both small branches exceed the
edge, while at the larger both lie below it, by the scalar expansion.
The intermediate value theorem supplies a root. Any convergent
subsequence of its scale coefficient has limit \(c_*\) by the same
comparison and \(Bm(b)\sim 2ac^3/3\) along sequences with limiting
coefficient \(c\). Thus these choices satisfy the standing assumptions,
and the strictly positive restricted gap gives the required ordering. In
particular \(w\asymp\theta_n d_n\) along the chosen sequence, even if
\(\theta_n\) tends to zero faster than every power. This is an existence
statement. It does not provide a finite-precision algorithm to locate
such sensitivities.

\subsection{Two adjacent cells
suffice}\label{two-adjacent-cells-suffice}

\textbf{Proposition.} Write \(z=z(l)\) for the finite majority peak in
Section 3 and set \[
 A_*=\frac{F'''(t)}8-\frac{F''(t)}{4t},\qquad
 \xi=\frac{z^2}{b^2}-\frac{v_b}{12}
 -\frac{2t}{F''(t)}
 \left(v_b A_*-\frac{\Phi(-\sqrt{v_b})}{b^2}\right).
\] Keep only the indices \(j\) satisfying \(|\xi-j-1/2|\le3/4\). There
are at most two and, if two, they are adjacent. For each nonempty
retained cell in \(\mathcal R_n\) let \(Y_j^*\) be its maximum of
\(Y_l\) and put \[
 D_j=S_F(l)-Y_j^*,\qquad
 c_j=a\exp\left(-1+\frac{2v_b(\xi-j-1/2)}{(v_b+1)t^2}\right).
\] Then uniformly for bounded \(l\), \[
 S_F(l)=\max_jY_j^*,\qquad
 \frac{\Delta_n(l)}{d_n}=\max_j(c_j-D_j/d_n)+o(1).
\] If \(\xi\) stays a fixed positive distance from integers, only
\(j=\lfloor\xi\rfloor\) is needed and its deficit is zero. Near an
integer the formula keeps the actual binomial deficit. The cutoff
\(3/4\) is asymptotic and gives no explicit onset.

\textbf{One reference phase.} We show \(\tau_c(v)=\xi+O(\varepsilon_n)\)
uniformly over the separations in \(\mathcal R_n\), with the polynomial
error convention of Section 3.2. In this proof \(y\) denotes the center.
With \(\Delta=b\sqrt v\), the weights of \(f(y-\Delta/2)\) and
\(f(y+\Delta/2)\) are \(1/2\pm\Delta/(4y)\) respectively. Thus \[
 V_y=f'(y)+b^2v\left(\frac{f'''(y)}8-\frac{f''(y)}{4y}
                  +\frac{f'(y)}{4y^2}\right)+O(b^4v^2).
\] The needed bounded derivatives through order five follow by
differentiating the majority density in Section 2 on a compact
neighborhood of \(t\).

For clarity, the central integral has the stronger estimate \[
 I_n=2\Phi(-\sqrt v)+O(b^2\varepsilon_n),\qquad
 \partial_y I_n=O(b^2\varepsilon_n).
\] Indeed on \(|s|\le N\) expand \(n\log\chi_Y(s)\) using the logarithm
continuous from zero. Its constant term is \(-v/2+O(v/B^2)\), the linear
term is \(O(Nvh)\), and the quadratic term is
\(-2vs^2+O(N^2 v(B^{-2}+\Delta^2))\). The remaining terms are
\(O(N^3vh)\). These bounds hold through one center derivative: use
Section 3.2 and \(B^2q=y^2+O(\Delta^2+B^{-2})\),
\(h/\Delta=2/y+O(\Delta^2+B^{-2})\) in the variance, and expand the
Bernoulli logarithm with remainder \(O(nq|sh|^3)\) through that
derivative. The leading constant and quadratic terms are independent of
\(y\). Exponentiation and integration therefore give a polynomially
small relative error on the Gaussian scale, with Gaussian tails beyond
\(N\) negligible. The full leading integral is \(P_{4v}g(0)\) from
Section 3.

Since \(W_y=1/2+O(\Delta^2)\), strict concavity first yields
\(z_c-z=O(b^2N)\) and then \[
 z_c=z-\frac{b^2v_b A_*-\Phi(-\sqrt{v_b})}{F''(t)}
 +O(b^2\varepsilon_n).
\] Here the tail changes by \(O(b^2|v-v_b|)\) by the scalar root
equation. Finally \[
 \tau(y,v)=y^2/b^2-v/12+O(v/B^2+b^2v^2).
\] To see why no isolated \(1/(b^2B^2)\) error occurs, divide numerator
and denominator of \(B^2u/h\) by \(\Delta\). The quotient extends
smoothly in \((\Delta^2,B^{-2})\) at zero. At \(\Delta=0\) it equals
\(y^2\) for every \(B\), and at \(B^{-2}=0\) it is
\(y\Delta/\log((y+\Delta/2)/(y-\Delta/2))\). Taylor expansion gives the
stated coefficient. Substitution proves the reference phase estimate.

\textbf{Near maximizers.} For each fixed \(K'>0\) consider any pair in
\(\mathcal R_n\) with \(S_F-Y_l\le K'd_n\). At its own separation, the
two full-period comparisons of Section 3.3 now cost at most an
additional \(K'd_n\) in value. Since \(d_n/b^4\) is polynomially small,
the derivative bound \(|U_0'|=O(b^2)\) is unchanged. Thus
\(\tau-\tau_c=O(1)\). The quadratic comparisons of Section 3.4 likewise
acquire only \(O(d_n/b^4)\) in normalized loss. The comparison points
need only be feasible in the original small-state domain, as \(S_F\)
dominates every all-magnitude line there. Consequently \[
 |\xi-j-1/2|\le 1/2+O(\varepsilon_n),\qquad
 vr=\frac{v_b}{v_b+1}(\xi-j-1/2)+O(\varepsilon_n).
\] This proves the screening assertion for the fixed optimum. Choose
\(K'\) larger than both the uniform bound on \(L_n/d_n\) in Theorem 3
and the bound on \(c_j\) in the retained cells. Larger deficits cannot
win either maximum. Among the remaining pairs \(L_n/d_n=c_j+o(1)\)
uniformly, so optimizing within a cell amounts to using its smallest
deficit. This proves the proposition.

\subsection{Unique maximization for each retained count
rule}\label{unique-maximization-for-each-retained-count-rule}

\textbf{Proposition.} For all sufficiently large horizons and bounded
\(l\), each retained index in Section 4.4 has a unique maximizer of
\(Y_l\) in its cell in \(\mathcal R_n\). It is also the unique maximizer
over \(X,D\in I\), \(X\le D\), for the rule using all magnitudes and
deciding for the positive state at counts at most \(j\). Its score can
be computed by a scalar level search with two independent univariate
concave maximizations. Ties between different rules are not excluded.

\textbf{Interior point.} In coordinates \((v,\tau)\) use the compact
strip \[
 |v-v_b|\le n^{-\kappa/4},\qquad |\tau-j-1/2|\le 1/v .
\] The center derivative in Section 3.2 and the reference phase estimate
give a unique local center for each point of this strip, within
\(O(b^2)\) of \(z_c(v)\). Conversely all points of this cell in
\(\mathcal R_n\) lie on this chart by strict center monotonicity near
\(t\). The bounds on \(X,D\) in \(\mathcal R_n\) are slack since their
distances from \(t\) are \(O(B^{-1}+b\sqrt N+b^2 N)\).

Uniformly on this strip the all-magnitude score is \[
 f(z)-g_b(v)+O(b^2 n^{-\kappa}).
\] Indeed the center differs from \(z\) by \(O(b^2 N)\), so the Taylor
estimate of Section 3 applies with this additional squared displacement
and a weight imbalance term \(O(b^4 N^2)\). For the overlap use (4) and
the central integral estimate in Section 4.4: the relative errors there
are bounded by a fixed polynomial in \(N\) times \(b+B^{-2}\), and the
lattice term is \(O(b^4 N)\). As \(g_b''(v)\asymp b^2\) on the strip,
either end in \(v\) loses order \(b^2 n^{-\kappa/2}\) compared with
\(v_b\). Neither end maximizes.

At any fixed separation, the quadratic in Section 3.4 is minimized at
displacement \((\tau_c-j-1/2)/(v+1)\) from the midpoint, of absolute
value at most \((3/4+o(1))/(v+1)\). At either phase boundary the
normalized excess is at least \(c/v\), larger than the polynomially
small remainder. Thus the maximum is interior and stationary in
\((X,D)\). Call its value \(q_*\), which tends to \(K\).

\textbf{Separation by a score level.} Put
\(R_j(s)=\Pr\{\operatorname{Bin}(n,s^2/B^2)>j\}\) and
\(m(s)=\lambda/2+p e(s/B)\). Write \(Y^{(j)}\) for the fixed rule score,
including outside its cell. Then \[
 \frac{Y^{(j)}-q}{W}
 =\underbrace{m(X)-R_j(X)-q/X}_{A_q(X)}
 +\underbrace{m(D)-1+R_j(D)-q/D}_{B_q(D)} .
\] The derivative of \(R_j\) is a positive constant times
\(s^{2j+1}(1-s^2/B^2)^{n-j-1}\). It increases up to
\(c=B\sqrt{(2j+1)/(2n-1)}\) and decreases thereafter. Thus \(R_j\) is
convex on the left and concave on the right. For \(q\) near \(K\),
\(m(s)-q/s\) is strictly concave on \(I\) taken sufficiently small: its
second derivative at the limit point is \(t\phi(t)-2K/t^3=F''(t)/t<0\).
The convergence is uniform by the majority formula. Hence \(A_q,B_q\)
are strictly concave on \(I\cap(0,c]\) and \(I\cap[c,\infty)\)
respectively.

Here \(c\to t\), \(j\sim t^2/b^2\) and \(R_j(c)\to1/2\) by the binomial
central limit theorem, since the mean differs from \(j\) by \(O(1)\) and
the variance diverges. Outside the split rectangle \(X\le c\le D\), the
rule's error sum is at least \(1/2-o(1)\). Its score is bounded away
below \(K\) since the overlap-free score is at most \(f(z)\) and \(W\)
is bounded below. The same exclusion holds at either split boundary. The
stationary maximizer just constructed is therefore strictly inside the
rectangle. At \(q=q_*\) both separated derivatives vanish there and the
sum is zero. Strict concavity proves the global assertion for that rule.
Equivalently, the sum of the two separate maxima has its unique zero
there as a function of \(q\), decreasing at a rate bounded away from
zero. No differentiation of a threshold at an integer is required.

\textbf{Precision of the reduction.} The preceding proof actually gives
\[
 \Delta_n/d_n=\mathcal D+O(\varepsilon_n),\qquad
 \mathcal D=\max_j(c_j-D_j/d_n).
\] Indeed on the screened pairs both \(v-v_b\) and the error in \(vr\)
are polynomially small. The exponential for \(L_n/d_n\) has bounded
argument there. At a fixed optimum \(c_j\) is bounded below by a
positive constant. Thus \(d_n\mathcal D\) may replace \(\Delta_n\) in
the additive and relative rate estimates of Sections 4.2 and 4.3,
enlarging constants if necessary. The deficits here must still be
evaluated using the binomial scores.

\textbf{Switching within a full two-cell window.} The following result
concerns the restricted branches. Use \(q=l/B\) as horizontal
coordinate. Suppose a bounded \(l\) range contains a full window
\(m-1/4\le\xi(l)\le m+1/4\) for an integer \(m\) that may depend on
\(n\). The phase increases strictly, since implicit differentiation
gives \(z'(l)=-1/(2Bp f''(z))>0\). Label the two cells \(- : j=m-1\) and
\(+ : j=m\). Write \(F_\pm=Y^*_{j}\) and let \(A_\pm\) be the maxima of
\(Y_l+G_A\) on the corresponding cells in \(\mathcal R_n\). Put \[
 \beta_n=\frac{b^2}{4t}\frac{v_b}{v_b+1},\qquad
 c_{\rm hi}=a e^{-1+1/t^2},\qquad c_{\rm lo}=a e^{-1-1/t^2}.
\] Each restricted envelope switches exactly once from the minus to the
plus cell in the window. Denote the switch coordinates by
\(q_F^\circ,q_A^\circ\). Uniformly over full windows, \[
 \boxed{\quad q_A^\circ-q_F^\circ
 =\frac{d_n}{\beta_n}
 \left(c_{\rm hi}-c_{\rm lo}+O(\omega_b)\right)>0 .\quad}
\] Thus feedback delays the switch in the nonpurchase coordinate. The
result does not assert that both switches appear in demand when a common
branch dominates.

\textbf{Cell comparison.} At each allowed \(v\) the whole phase strip of
Section 4.5 is feasible for both cells. The normalized quadratic loss of
Section 3.4 holds on both strips: replacing \(O(n^{-\kappa/2})\) by
\(O(n^{-\kappa/4})\) in the estimate for \(v-v_b\) still gives
polynomial precision. In unnormalized units the common reference height
at this \(v\) is \(U_0(z_c)+M_0(z_c)/12\). The minimum loss divided by
\(ab^4/t^2\) in cell \(j\) is \[
 \frac{v_b}{v_b+1}(\xi-j-1/2)^2+O(\varepsilon_n).
\] The quadratic minimizer lies inside the strip. This formula applies
also to the adaptive score because \(G_A=O(d_n)\) there and \(d_n/b^4\)
is polynomially small. The displayed main term is independent of \(v\),
so maximizing the common reference height over the same \(v\) interval
gives, for \(U=F,A\), \[
 U_+-U_-=\frac{ab^4}{t^2}
 \left(2\frac{v_b}{v_b+1}(\xi-m)+O(\varepsilon_n)\right).
\] The two cells exhaust the restricted maxima by Sections 3.4 and 4.4
applied at either optimizer. In particular the differences have opposite
signs at the ends and every zero satisfies \(\xi=m+O(\varepsilon_n)\).
This last approximation alone cannot resolve a displacement on the scale
\(d_n/b^4\) in phase.

\textbf{Slope comparison.} At every cell maximizer for either score,
comparison at its own \(v\) with the quadratic minimum gives \[
 \tau=j+1/2+\frac{\xi-j-1/2}{v_b+1}+O(\varepsilon_n).
\] Indeed the normalized excess is \((v+1)\) times squared displacement,
and taking square roots preserves polynomial precision. For any two
active points in opposite cells at the same \(q\), their centers satisfy
\[
 y_+-y_-=\frac{b^2}{2t}
 \left(\frac{v_b}{v_b+1}+O(\varepsilon_n)\right).
\] This follows by subtracting the two expansions of \(\tau(y,v)\) in
Section 4.4, since \(v_+-v_-=O(n^{-\kappa/4})\). The slope of an
individual line in \(q\) is \(W(1-e(x)-e(d))\). As a function of \(y\)
and \(b^2v\) it is smooth with bounded first derivatives near \((t,0)\)
by symmetry in the separation and the majority derivative bounds. Its
center derivative there tends with polynomial precision to
\((y/2-F(y))'|_{y=t}=1/2\). The change due to \(b^2(v_+-v_-)\) is
\(O(b^2\varepsilon_n)\). Thus the difference of active slopes is
\(\beta_n(1+O(\varepsilon_n))\).

Each cell is fixed throughout the window and its maximum of affine
functions is Lipschitz and convex. At a differentiability point any
active slope equals the derivative by testing that line on both sides.
Integrating the almost-everywhere derivative gives the same slope
difference for every secant of \(U_+-U_-\). This proves uniqueness of
both crossings without differentiating any lattice error or assuming
uniqueness of an adaptive tree.

\textbf{Fine displacement.} At the fixed crossing, both cells have zero
fixed deficit. At their fixed and adaptive maxima the displacement
formula above gives \(L_n/d_n=c_j+O(\varepsilon_n)\). Testing each
objective at the other's maximizer and using Section 3.9 therefore
yields \[
 A_\pm-F_\pm=d_n(c_j+O(\omega_b)).
\] This argument works throughout the window. At \(q_F^\circ\),
\(c_{m-1}=c_{\rm hi}+O(1/v_b)\) and \(c_m=c_{\rm lo}+O(1/v_b)\). Hence
the adaptive difference there is negative. Dividing its magnitude by the
adaptive secant slope proves the boxed formula.

Equivalently, for bounded \(u=\beta_n(q-q_F^\circ)/d_n\) in the window,
\[
 \frac{S_A(Bq)-S_F(Bq)}{d_n}
 =\max\{c_{\rm hi},u+c_{\rm lo}\}-\max\{0,u\}+O(\omega_b).
\] Indeed \(\xi\) changes by \(O(d_n/b^4)\) on this scale by the
derivative of \(z\). Subtract the minus fixed score in both maxima and
apply the secant estimate. The transition is constant, then linear with
slope minus one, then constant in the rescaled coordinate.

\textbf{Visible switches.} Suppose also that the full window lies in a
fixed compact subinterval of \((0,2K)\) and \(b=n^{-\alpha}\) with
\(1/6<\alpha<1/2\). Here both small branches dominate \(T\) by Section
4. Define the actual switch prices \(C_i^\circ=S_i(Bq_i^\circ)/B\) for
\(i=F,A\). Then \[
 C_A^\circ-C_F^\circ
 =\frac{H d_n}{B\beta_n}(c_{\rm hi}-c_{\rm lo}+O(\omega_b)).
\] Indeed the adaptive secant in \(q\) has slope
\(H+O(b\sqrt N+B^{-1})\), and the additional vertical gap at the fixed
switch is \(O(d_n)\), negligible at this precision. For bounded
\(u_C=B\beta_n(C-C_F^\circ)/(H d_n)\) we also have \[
 \frac{H(p_A(C)-p_F(C))}{d_n}
 =\max\{c_{\rm hi},u_C+c_{\rm lo}\}-\max\{0,u_C\}+O(\omega_b).
\] These are switches of the maximizing count cell as price varies. They
are distinct from a sensor change during an individual experiment. The
fixed inverse stays in the window since the distance to either phase
boundary in \(q\) is of order \(b^2\) and \(d_n/\beta_n=o(b^2)\). Its
rescaled coordinate differs from \(u_C\) by \(O(b\sqrt N+B^{-1})\) by
the fixed secant bound. Both purchases are interior, so divide the
restricted gap there by the adaptive secant slope as in Section 4.2.
This proves the formula.

\subsection{Variation across interior
prices}\label{variation-across-interior-prices}

\textbf{Corollary.} Let \(b=n^{-\alpha}\) with \(1/6<\alpha<1/2\) and
sample \(C\) uniformly from any fixed nondegenerate closed fractional
subinterval of \((C_-,C_+)\) strictly inside its ends. Then \[
 \log\frac{H(p_A(C)-p_F(C))}{a d_n}
 \ \Longrightarrow\ {\rm Uniform}[-1-1/t^2,-1+1/t^2].
\] This is randomness in the sampled price only. The coefficient
generally varies with price even after the common decay scale is
removed.

\textbf{Proof.} Uniformly on that subinterval \(l_F\) ranges between
limits strictly inside \((0,2K)\), by the width and secants in Section
4: \(l_*\to2K\), and on each compact interior range \(S_F\) dominates
\(T\) since \(Q_n\to tK\). More explicitly the fractional price at
\(C=S_F(l)/B\) tends uniformly there to \(l/(2K)\). The secant bounds
for \(S_F\) show that uniform price measure pulls back to uniform length
on the corresponding \(l\) interval up to relative \(o(1)\) on every
subinterval. Both clipping terms in Theorem 3 dominate \(d_n\) there
since \(Bd_n\to0\).

Only \(z\) depends on \(l\) in \(\xi\). Differentiating \(f'(z)=0\)
gives \(z'=-1/(2Bp f''(z))\), so \[
 \xi'(l)=\frac{-t}{F''(t)B b^2}(1+o(1))\longrightarrow+\infty
\] uniformly. Thus \(\{\xi\}\) tends in law to uniform on \([0,1]\): the
two partial periods have vanishing mass and the inverse derivative is
asymptotically constant on the full periods. Outside any fixed
neighborhood of integers, the preceding proposition and Theorem 3 give
the displayed log variable as \(-1+2(\{\xi\}-1/2)/t^2+o(1)\). Shrinking
the excluded neighborhood proves the claim.

\subsection{Sampling the entire strict interval and the switch
delays}\label{sampling-the-entire-strict-interval-and-the-switch-delays}

\textbf{Theorem 3A (two sampling laws).} Keep \(b=n^{-\alpha}\),
\(1/6<\alpha<1/2\). Draw \(C\) uniformly on the entire open interval
\((C_-,C_+)\). Define \[
 V_C=\frac{C-C_-}{C_+-C_-},\qquad
 Z_C=\frac{H(p_A(C)-p_F(C))}{d_n},\qquad
 \delta_n=\frac{d_n}{b^4}=e^{-v_b/t^2}.
\] Let \(\mathcal E_n\) be the event that at their respective inverse
prices both menus have interior purchase probabilities and strictly
active small branches, but the maximizing count cells differ. Cell
labels refer to the least favorable pairs, not the sensors chosen at
individual readings. Ignore ties, which have zero price measure. Put
\(L_0=c_{\rm lo}\), \(U_0^*=c_{\rm hi}\), and let \(F_{\log}\) and
\(F_{\rm lin}\) denote the distribution functions of the log-uniform and
uniform laws, respectively, on \([L_0,U_0^*]\). Thus \(F_{\log}\) has
density \(t^2/(2z)\) there. Uniformly in \(0\le x\le1\) and real \(z\),
\[
 \begin{aligned}
 \Pr(V_C\le x,Z_C\le z)&=xF_{\log}(z)+O(\omega_b),\\
 \Pr(V_C\le x,Z_C\le z,\mathcal E_n)
 &=\delta_n\left[\frac{t^2}{2a}\,x
 \min\{[z-L_0]_+,U_0^*-L_0\}+O(\omega_b)\right].
 \end{aligned}
\] In particular, \[
 \Pr(\mathcal E_n)=\delta_n
 \left[\frac{t^2}{e}\sinh(1/t^2)+O(\omega_b)\right].
\] Conditional on \(\mathcal E_n\), the joint distribution function is
\(xF_{\rm lin}(z)+O(\omega_b)\). The limiting conditional density is
proportional to \(z\) times the unconditional limiting density. The
conditional law gives equal weight to equal lengths on the gap scale,
while the unconditional law gives equal weight to equal lengths on the
log scale. The second estimate is on the smaller scale \(\delta_n\) and
cannot be obtained by subtracting two estimates with absolute error
\(O(\omega_b)\).

\textbf{Price coordinates and the ends.} In this regime \(S_F(0)>E(0)\),
\(l_*\to2K\), and \(W_C=C_+-C_-\sim2KH/B^2\). The prices with adaptive
saturation have length \(O(d_n/B)\) by the restricted gap at zero. The
fixed branch reaches \(E\) at some \(l_e<l_*\), with \(l_*-l_e=O(Bd_n)\)
by the slope separation of \(E\) and \(S_F\) and the restricted gap at
\(l_*\). The edge portion therefore also has price length \(O(d_n/B)\).
On the remaining open price interval both small branches are strictly
active and interior. For counting windows use the phase
\(\varphi(C)=\xi(l_F(C))\) there. Every secant of \(\varphi\) has slope
\[
 R=\frac{tB}{8aH b^2}
\] times \(1+O(\varepsilon_n)\), where \(\varepsilon_n\) denotes a
polynomially small error with exponent allowed to decrease. Indeed the
derivative of \(\xi\) in Section 4.6 has polynomial relative precision
by the finite majority estimates, and the slope of \(S_F(Bq)\) in \(q\)
is \(H+O(b\sqrt N+B^{-1})\). Moreover \(RW_C\asymp1/(Bb^2)\) grows
polynomially, while the discarded price fraction is \(O(Bd_n)\). The two
inverse phases differ by \(O(d_n/b^2)\) by the uniform demand bound and
the derivative of \(\xi\).

\textbf{Ordinary sampling.} On any initial fraction \(x\) of the full
price interval the measure, divided by \(W_C\), of phases with
fractional part in an interval \(J\) is \(x|J|+O(\varepsilon_n)\). This
follows by summing over full periods and bounding two partial periods by
\(O(1/(RW_C))\). Outside polynomially small neighborhoods of the
integers, every candidate within a fixed sufficiently large multiple of
\(d_n\) of the fixed maximum is in the cell \(\lfloor\varphi\rfloor\) by
the near-maximizer estimate of Section 4.4. The winning deficit is zero
in the cell reduction. Section 4.2 and the adaptive secant from the two
inverse arguments now give \[
 \log(Z_C/a)=-1+2(\{\varphi\}-1/2)/t^2+O(\omega_b).
\] The coefficient \(v_b/(v_b+1)\) costs only \(O(1/v_b)\). The excluded
price fraction is polynomially small. Bounding the distribution function
between the two shifted log thresholds proves the first estimate,
including thresholds arbitrarily close to either end of the limiting
support.

\textbf{Counting delays.} A disagreement is possible only within \(1/8\)
of an integer in fixed phase eventually, by Section 3.4 at both
optimizers and their phase proximity. In a complete window
\(|\varphi-m|\le1/4\) within the interior price range, both switches
thus occur near its center. To see this even close to an end of the full
price interval, the two inverse phases at the window endpoints differ by
\(o(1)\), and each passes through \(m\pm1/8\). The slope and crossing
proofs of Section 4.5 apply on this smaller range. The price calculation
there uses only interior small inverses, and the entire bounded rescaled
neighborhood of the switch lies inside the window because
\(d_n/b^4\to0\). Thus disagreement occurs precisely between the two
switch prices, up to endpoints. With \(s_n=H d_n/(B\beta_n)\) the length
of that segment is \[
 s_n(U_0^*-L_0+O(\omega_b)).
\] In the coordinate \(u=(C-C_F^\circ)/s_n\) the gap is
\(U_0^*-u+O(\omega_b)\) on the segment, including a possible
\(O(\omega_b)\) extension past the limiting right end. Sandwiching the
sublevel set between shifted linear thresholds gives length \[
 s_n\left(\min\{[z-L_0]_+,U_0^*-L_0\}+O(\omega_b)\right)
\] for \(Z_C\le z\). No monotonicity of the finite gap is needed.

A partial window must be bounded on the delay scale, not charged as one
whole period. On disagreement both cells are available at the fixed
inverse. Their fixed scores differ by \(O(d_n)\) there: at the adaptive
inverse each cell's adaptive advantage is \(O(d_n)\), and moving back
changes the fixed cell scores by \(O(d_n)\) by bounded slopes in \(q\).
The fixed difference has secant slope at least \(\beta_n/2\) in \(q\) by
Section 4.5, whose slope proof is local and requires no crossing. Hence
even a truncated window contributes at most \(O(s_n)\) in price, using
the fixed price secants. This also gives zero measure for cell ties by
strict increase of the cell difference for each menu.

On the initial fraction \(x\) there are
\(xRW_C+O(1+\varepsilon_n RW_C)\) complete windows and at most two
partial windows, counting only the interior range. Since \[
 R s_n=\delta_n\frac{t^2}{2a}(1+1/v_b),
\] summing the lengths and dividing by \(W_C\) proves the second
estimate. The identity \(U_0^*-L_0=2a e^{-1}\sinh(1/t^2)\) gives the
stated probability. Division by this probability is justified by the
positive leading coefficient.

\section{Critical displacement}\label{critical-displacement}

Integrating the normal tail by parts gives \[
 m(b)=ab^2(v_b+2+O(1/v_b)).
\] This proves the power-law classification by \(v_b\sim4\alpha N\). At
\(b=c n^{-1/6} N^{-1/3}\) it gives \(Bm(b)\to2ac^3/3\). For the tied
coefficient \(c_*\) put \(T_0=\log N\) and take exactly \[
 b=c_* n^{-1/6}N^{-1/3}(1+(uT_0+w_0)/N),\quad
 d_0=2\log\frac{t}{2a\sqrt{2\pi}c_*^2}-\log(2/3).
\] Substitution into the scalar root equation (left derivative at least
one) gives \(v_b=2N/3+T_0/3+d_0+O(T_0/N)\). Consequently \[
 \begin{aligned}
 Bm(b)/(ac_*^3)={}&2/3+
 [(2u+1/3)T_0+2w_0+d_0+2]/N\\
 &+(2u^2+u)T_0^2/N^2+O(T_0/N^2).
 \end{aligned}
\] As \(R_n\) is polynomially small here, agreement follows for
\(u>-1/6\) (including the unperturbed coefficient), or \(u=-1/6\) and
\(w_0>-1-d_0/2\). All remaining cases in this exact family have a strict
interval: at double cancellation the coefficient of \(T_0^2/N^2\) is
\(-1/9\). Extra perturbation terms at a tie require a new comparison.

\subsection{Sampling across the critical
window}\label{sampling-across-the-critical-window}

\textbf{Theorem 3B (phase length and subsequential laws).} Use the exact
tied family above and put \(w_c=-1-d_0/2\). In the cases with a strict
interval draw \(C\) uniformly from it. Keep \(Z_C\) from Section 4.7.
Write \[
 P_n=\frac{Q_n}{4aBb^2},\qquad
 J(r)=a\exp(-1+2(r-1/2)/t^2),\quad 0\le r\le1.
\] The two one-sided values \(J(0),J(1)\) are \(c_{\rm lo},c_{\rm hi}\).
In the following list \(U\) is uniform on \([0,1]\).

\begin{itemize}
\tightlist
\item
  If \(u<-1/6\), then \(P_n\sim-(2u+1/3)T_0/4\to\infty\) and \(Z_C\)
  converges in law to \(J(U)\).
\item
  If \(u=-1/6\) and \(w_0<w_c\), then \(P_n\to P=(w_c-w_0)/2>0\). The
  complete set of subsequential laws is \[
   \mathcal L\big(J(\{\theta+P U\})\big),\qquad 0\le\theta<1 .
  \] The full sequence converges exactly when \(P\) is an integer, in
  which case its law tends to that of \(J(U)\).
\item
  If \(u=-1/6\) and \(w_0=w_c\), then \(P_n\sim T_0^2/(36N)\to0\). The
  complete set consists of all point masses on
  \([c_{\rm lo},c_{\rm hi}]\) and all mixtures \[
   r\,\delta_{c_{\rm hi}}+(1-r)\,\delta_{c_{\rm lo}},\qquad 0\le r\le1 .
  \] Here \(\delta_z\) denotes a unit mass at \(z\). These are limits
  under sampling at a given horizon, without averaging over horizons.
  The random variable is the scaled gap, not its logarithm.
\end{itemize}

\textbf{Which narrow intervals are covered?} In all three strict cases
of this theorem, \[
 \frac{S_F(0)-E(0)}{d_n}
 =\frac{Q_n+O(R_n)}{Bd_n}\longrightarrow+\infty .
\] Indeed \(Q_n\) decays at most logarithmically in \(n\), whereas
\(R_n\) and \(Bd_n\) decay polynomially up to logarithmic factors. Even
when \(P_n\to0\), the scaled price width \(B(C_+-C_-)\) is much larger
than \(d_n\). In Section 4.3 the triangular profile instead assumes
\(S_F(0)\le E(0)<S_A(0)\) and the scaled width is \(O(d_n)\). It
describes the gap as a function of fractional price. The point masses
here describe the distribution of the normalized gap under uniform
pricing. The tuning by continuity in Section 4.3 need not belong to this
exact family.

\textbf{Length calculation.} Since \(Bb^2=c_*^3(1+o(1))/N\), the
expansion above gives all three estimates for \(P_n\). In each case
\(Q_n>0\) dominates every polynomially small error. By Section 4,
\(l_*=2Q_n/t+O(R_n)\) and \(S_F(0)>E(0)\). Let \(l_e\) be the fixed
small branch's intersection with \(E\). As in Section 4.7,
\(l_*-l_e=O(Bd_n)\) by the separation of slopes, and the saturation and
edge pieces together have price length \(O(d_n/B)\). Their relative
length is \(O(Bd_n/Q_n)\), polynomially small. On the remaining interval
\(l_F\) runs from \(O(Bd_n)\) to \(l_e\). Every secant of \(\xi(l)\) has
slope \(t/(8aBb^2)\) times \(1+O(\varepsilon_n)\) by the majority
derivative formula. Thus the initial phase and the length of the phase
interval there are \[
 \theta_n+O(\varepsilon_n),\qquad P_n(1+O(\varepsilon_n)),
 \qquad \theta_n=\xi(0).
\] Here and below polynomial exponents may decrease. In particular all
inverse powers of \(P_n\) cost at most powers of \(N\). The small-branch
price secants have slope \((H/B^2)(1+O(\varepsilon_n))\) in \(l\). These
secant bounds imply that the conditional phase law differs in total
variation from uniform on \([\theta_n,\theta_n+P_n]\) by
\(O(\varepsilon_n)\): the inverse map has derivative between the
reciprocal slope bounds almost everywhere, and the endpoint shifts
divided by the length are polynomially small.

\textbf{Accuracy at double cancellation.} In the shrinking case set
\(h_0=-T_0/6+w_c\). The leading equivalent alone can converge slowly.
More precisely, \[
 P_n=\frac{4h_0^2+4h_0+T_0/2+3d_0/2+3}{4N}
 +O(T_0^3/N^2).
\] Indeed substitution in the scalar equation yields \[
 v_b=2N/3+T_0/3+d_0+
 \frac{-4h_0-T_0/2-3d_0/2}{N}+O(T_0^2/N^2).
\] The derivative of the left side is at least one, so the substitution
residual controls the error. By the root identity and two integrations
by parts, \(m(b)/(ab^2)=v_b+2-2/v_b+O(v_b^{-2})\). Now
\(4P_n=(2N/3)(1+h_0/N)^{-3}-m(b)/(ab^2)\) exactly. The constant-order
cancellation uses \(-2h_0=T_0/3+d_0+2\), and \(2/v_b\) contributes
\(3/N\).

\textbf{Transfer to the gap.} There are \(O(1+P_n)\) possible integer
seams. Their polynomially small neighborhoods from Section 4.4 have
total probability \(O(\varepsilon_n(1+P_n)/P_n)\), still polynomially
small. Outside them the ordinary sampling estimate of Section 4.7
applies pointwise. Consequently for every function \(h\) bounded by one
with Lipschitz constant at most one, \[
 \left|E h(Z_C)-\int_0^1 h(J(\{\theta_n+P_n s\}))\,ds\right|
 =O(\omega_b).
\] This weak comparison allows limiting atoms. It does not claim uniform
convergence of distribution functions at jumps.

When \(P_n\) diverges the incomplete periods cost \(O(1/P_n)\). At a
finite positive limit take a subsequence of starting phases converging
modulo one. Only finitely many \(s\) can land on a seam, so bounded
convergence gives the displayed law. Writing \(P=k+\rho\) with integer
\(k\) and \(0\le\rho<1\), the phase density on the circle is \(k/P\)
plus \(1/P\) on an arc of length \(\rho\) starting at \(\theta\).
Distinct arcs yield distinct laws since \(J\) is strictly increasing.
When \(P_n\to0\), a segment missing the seam gives a point mass along
every subsequence with a limiting one-sided phase. A segment crossing
the seam splits into two parts tending to the high and low endpoints,
respectively. Extracting a convergent fraction before the crossing
exhausts the possibilities.

\textbf{Realizing the phases with integer horizons.} In \(\theta_n\)
replace \(z(0)\) by \(t\) and allow the horizon to be a real variable
\(s\), obtaining a smooth phase \(\Theta(s)\) from Section 4.4. At
integers the error is \(O(1/(nb^2))\) by the majority estimate through
one derivative and strict curvature. In the variable \(N=\log s\), the
derivative of \(\log b\) is \(-1/6+O(1/N)\). The scalar equation gives
\(dv_b/dN=O(1)\), and \(\Phi(-\sqrt{v_b})/b^2\) has bounded derivative
by that equation and the tail bound. Hence \[
 \Theta(s)\sim t^2/b(s)^2,\qquad
 \Theta'(s)\sim t^2/(3s b(s)^2).
\] The phase is unbounded and eventually increasing with increments
polynomially smaller than \(P_n\). Solving \(\Theta(s)=m+\theta\) for
large integers \(m\) and rounding to the nearest horizon realizes every
fixed phase modulo one. In the shrinking case, to prescribe a high-side
fraction \(0<r<1\), solve instead \[
 \Theta(s)+r\,\frac{(\log\log s)^2}{36\log s}=m .
\] The added derivative is negligible and rounding costs \(o(P_n)\) in
phase. The seam then lies \(rP_n+o(P_n)\) past the start. The endpoint
masses follow by taking \(r=0,1\) in this construction. This proves
attainability and completes the classification.

\section{Finite checks and scope}\label{finite-checks-and-scope}

For fixed \(0<b<1\) the localization proof also applies: the bounded
two-state candidate would require \(X,D\to t\) and vanishing overlap,
impossible since \(n(d-x)^2=(D-X)^2/b^2\to0\) and sign affinity is at
least \(1-O(1/n)\). Thus fixed sensitivities eventually give agreement
at every price.

\textbf{Scope check.} Purity concerns restricted maximizing pairs in the
large-horizon regime. It is false as a blanket finite claim for
arbitrary pairs. For example, with states \(.10,-.30\), \(b=.24\) and
\(n=27\), exact list enumeration gives strictly smaller overlap with 26
magnitudes and one sign than with all magnitudes. The accompanying
integer recursion also minimizes over feedback trees for this pair.
These tests compare conditional experiments and do not themselves
compute minimax demand.

\textbf{Finite global check for all magnitudes.} Fix \(I=[0.55,0.95]\),
\(n=100001\), \(l=0\) and exactly
\(b=0.0599439783235943648476158859877\). Over the entire ordered square
in these scaled coordinates, the unique winning count rule is 165. The
fixed-rule maxima for 164 and 165 respectively are enclosed within
\(10^{-23}\) of \[
 0.16758480419542814150807,\qquad 0.16758480419542926294329 .
\] The assertion is for all magnitudes in this box. The next subsection
treats the mixed lists separately.

Here are details of the rational replay in the accompanying files. With
\(k=(n-1)/2\), the scaled majority derivative is \(-C(1-s^2/n)^k\),
where \(C=\sqrt n\binom{2k}k/(2\cdot4^k)<0.4\). Thus the second
derivative is below \(0.38\), dominated by \(2q/s^3\) for \(q\ge0.167\).
The majority error is below \(0.30\) on the box. For \(j\le79\) the
upper tail at the left endpoint exceeds \(0.30\), and for \(j\ge270\)
the lower tail at the right endpoint exceeds \(0.30\). For each
intermediate index both tails at the split exceed \(0.30\). These
comparisons exclude all unsplit cases at the tested levels since
\(W\le0.475\) and \(0.475(0.60-0.30)<0.167\).

On the remaining rectangles, tangent lines to the separated functions
bound their maxima from above, and evaluation gives lower bounds. The
rational checker verifies the trial points lie on the required sides,
using squared coordinates. It bounds the majority polynomial by
integrating through term 25 starting at zero and bracketing with term 26
by alternation. It encloses the square root by integer square root and
computes binomial masses by outward rounding on a grid of step
\(10^{-240}\), using repeated squaring and the downward mass recurrence.
The supplied points need not be exact stationary points. All competitors
to 165 fall below its stated lower level. Strict concavity proves
uniqueness for the winning rule. Since optimal all-magnitude testing
uses a count threshold, this exhausts the all-magnitude comparison.

\subsection{A finite separation between fixed and adaptive
sensing}\label{a-finite-separation-between-fixed-and-adaptive-sensing}

\textbf{Proposition.} Fix \(n=100001\),
\(b=0.0599439783235943648476158859877\) exactly, \(l=0\) and
\(0.55\le X\le D\le0.95\). In this box the restricted fixed optimum uses
only magnitudes. Every list containing a sign falls strictly short. An
adaptive tree strictly improves on this optimum. This claim concerns the
scaled pair score at \(l=0\), not the full price envelope.

Let \(q_0=0.16758480419542926294328\) be the verified lower level for
rule 165. We bound the score minus \(q_0\), divided by \(W\), for every
competing list. The overlap-free part is \[
 e(X/B)-q_0/X+e(D/B)-q_0/D<0.012
\] by the tangent at \(0.75\) and the preceding concavity check. For
\(\Delta=D-X\le0.105\), the single-reading affinities of both sensors
are at least \(1-0.105^2/(2B^2\cdot0.997)\) by the arcsine formulas and
the mean value theorem. Half the squared product affinity exceeds
\(0.019\), excluding this range.

\textbf{Kernel comparison with finite constants.} Use the one-sided
kernel of Section 3.7 with \(\lambda=z+1/2\). Take \(z=20\) for
\(\Delta\ge0.105\), or \(z=36\) for \(\Delta\ge0.17\). We verify the
comparison in both cases. Write \(S=X+D\), \(r=\Delta/S\),
\(L_0=0.0061\). Both sign log jumps have modulus at most \(L_0\) since
\(S\le1.9\) and \(X/\sqrt n,D/\sqrt n<0.004\). In units of \(S^2/(2n)\)
the weighted sign integral over the full line is at most \[
 R=\exp(\lambda L_0)/0.996 .
\] Over the positive half-line the bound is \(R/2\): the unweighted
contribution for one reversing outcome of masses \(p_1,p_2\) is
\(2(\sqrt{p_1}-\sqrt{p_2})^2\), with both masses at least \(0.996/2\).

For a nonpositive cutoff the positive half-line magnitude integral alone
is at least \[
 \frac{2n}{B^2(z+1)}\left[r-\frac{(1-r)^2}{4z}\right]
\] in the same units, by integrating the untruncated expression as in
(5). For a cutoff between zero and \(L_0\), replace \(r\) in the first
term by \(r(1-(z+1)L_0)\) since the discarded integrand is bounded by
\(d^2-x^2\). The bounds exceed \(R\) and \(R/2\) respectively, as
checked at \(r=\Delta_{\min}/(1.9-\Delta_{\min})\) by monotonicity.
Larger cutoffs have no sign contribution. This proves
\(T_Y F_*\le T_Z F_*\).

\textbf{Intermediate separation.} For \(0.105\le\Delta\le0.17\) the
overlap is at least \(0.96\) times the all-magnitude overlap. Indeed the
kernel comparison applies from the root, and \(F_*/g\ge1-c(20)>0.96\):
after division by \(g\), each translated term is minimized at zero by
the triangle inequality. We add the nonnegative allowance
\(0.05(0.17-D+X)\) to the divided score bound to enforce the separation
constraint.

\textbf{Large separation.} For \(\Delta\ge0.17\) move one sign to the
front, possible for every mixed fixed list by conditional independence.
Bound its overlap below by \((T_Z T_Y^{n-1}F_*)(0)\) with \(z=36\). This
even allows arbitrary feedback after that first sign. For count \(i\) in
\(m=n-1\) magnitudes, let \(P_i,Q_i\) be the masses under \(x,-d\). Its
contribution is \(Q_i H_*(P_i/Q_i)\), where \[
 H_*(u)=\sqrt u\,(T_ZF_*)(\log u).
\] This is concave as a positive mixture of minima of affine functions,
by the convolution formula. For \(u\ge1.04\) it equals one since
\(1.04>e^{L_0}(37/36)\). For all positive \(u\), \[
 H_*(u)\ge u-1.04\,c(36)u^{37}.
\] Indeed before the sign operator the corresponding function equals
\(u-c(36)u^{37}\) up to \(37/36\) and one thereafter, with the
polynomial attaining its maximum there. The sign multiplies the
polynomial penalty by \(E_x e^{36U_Z}\le1.04\). This follows from
\(E_x e^{-U_Z}=1\), hence \(E_x U_Z\le e^{L_0}L_0^2/2\), and a
second-order exponential bound.

For \(u<0.84\) this gives \(H_*(u)\ge0.999978u\). Between 0.84 and 1.04
use chords on the grid \[
 0.84,\quad0.94,\quad0.98,\quad1,\quad1.04
\] using the polynomial lower values except for the final value one.
Successive ratios \(P_i/Q_i\) decrease by a factor \(e^h>1.04/0.84\)
since \(h\ge2\Delta/D\). Thus at most one count needs a chord. Let \(j\)
be the last count with ratio at least 0.84. Such a count exists since
the initial ratio exceeds one. Lower counts contribute their full
\(Q_i\), higher ones at least \(0.999978P_i\).

\textbf{Rational verification.} Each case gives an overlap lower bound
of the form \[
 A\Pr_X(i>j)+r_1P_j+D_1\Pr_D(i<j)+w_1Q_j .
\] Here the count laws use probabilities \(X^2/B^2,D^2/B^2\). For the
intermediate case \(m=n\) and \((A,D_1,r_1,w_1)=(0.96,0.96,0,0.96)\)
with the all-magnitude threshold. For large separation
\((A,D_1)=(0.999978,1)\) and \((r_1,w_1)\) is a chord's slope and
intercept, or \((0,1)\) above the grid. Always \(0\le r_1\le A\) and
\(0\le w_1\le D_1\).

For each case the two error terms are nonnegative combinations of
adjacent tails. The split rectangle now uses \[
 X^2\le B^2(2j-1)/(2m-1),\qquad
 D^2\ge B^2(2j+1)/(2m-1).
\] On it the separated score bounds are concave as before. For
\(j\le79\), \(j\ge270\), or outside this rectangle, the checker verifies
a relevant strict tail above \(0.30\) by monotonicity and endpoint
evaluation. Even after discounting and allowing the intermediate linear
term this exceeds the overlap-free bound. For \(80\le j\le269\) the
checker uses rational tangents on every nonempty rectangle. In all six
cases the divided score residual is less than \(-3\cdot10^{-8}\). The
grid step for outward arithmetic in this replay is \(10^{-200}\). Trial
points are supplied as integers in units of \(10^{-12}\). This proves
the fixed assertion.

\textbf{Strict feedback gain.} At the winning pair \(165<\tau<166\),
since a tie would also make an adjacent count rule optimal. Observe
magnitudes up to time \(n-1000\). If exactly 166 successes occurred, use
signs for all remaining readings, otherwise continue with magnitudes. In
the selected branch every original terminal log ratio is negative. With
all positive signs the new terminal log ratio is \[
 (\tau-166)h+1000(U_Z^+-u)>0 .
\] Indeed throughout the box \(h<1.11\), \(u<0.0017\), and
\(U_Z^+\ge (X+D)/(\sqrt n+X)>0.0034\) by the logarithm integral. The
selected branch has positive probability and the old constant decision
is still available. Strict reversal on a positive-mass event strictly
reduces overlap. This proves existence of a gain without estimating its
practical size.

\subsection{A certified change of maximizing
cell}\label{a-certified-change-of-maximizing-cell}

\textbf{Theorem 4 (finite restricted example).} Retain the box, exact
sensitivity, \(n=100001\) and \(l=0\) of Section 6.1. Denote the two
scaled maxima on this box by \(S_A^{\rm box},S_F^{\rm box}\). Then \[
 3.48\cdot10^{-15}<S_A^{\rm box}-S_F^{\rm box}<1.31\cdot10^{-14}.
\] Every adaptive maximizing pair has \(164<\tau<165\), whereas the
fixed optimum has \(165<\tau<166\). The index refers to the hypothetical
all-magnitude threshold at a pair, not a decision rule imposed on an
adaptive tree.

\textbf{Constructive lower bound.} Use the last trial point for rule 164
in the rational replay of Section 6, approximately
\((0.671526767,0.870618292)\) in scaled coordinates. Its baseline rule
score is greater than \(0.16758480419542814150806\). Reserve 445
readings. If the initial magnitude count is not 165, complete the
original rule. Otherwise use signs until, at sign time \(i\) with \(k\)
positive signs, \[
 9753 k\ge248617+5731 i .
\] At the first hit return to magnitudes for the remaining \(445-i\)
readings. Decide positive exactly when there was a hit and no subsequent
magnitude success. Without a hit decide negative. The original decision
was always negative on this prefix.

For state \(s\) write \(P_s\) for the probability of exactly 165 initial
successes, \(p_s=(1+bs)/2\), and \(N_{ik}\) for the number of sign
strings first hitting at \((i,k)\). The probability of a changed
decision is \[
 H_s=P_s\sum_{i,k}N_{ik}p_s^k(1-p_s)^{i-k}(1-s^2)^{445-i}.
\] Pascal addition of surviving counts followed by removing all hits
gives the integers \(N_{ik}\). The score increases by \(W(H_x-H_{-d})\).
Rational lower evaluation gives more than \(4.6051\cdot10^{-15}\).
Subtract the fixed upper level \(0.16758480419542926294330\) from the
improved score to get the stated lower bound. The trial rule is
sufficient, without assuming it is optimal. For comparison, at the rule
165 trial point the original 1000-sign block after count 166, deciding
positive at 617 or more positive signs, beats the fixed upper level by
over \(5.86\cdot10^{-20}\).

\textbf{Screening all feedback trees.} Reapply the bounds of Section
6.1. The two ranges below separation 0.17 already allow feedback. In the
large range apply the kernel at the root with \(z=36\), with no forced
sign. Thus \(m=n\) and the lower polynomial is \(u-c(36)u^{37}\). Keep
the same grid, now with \(A=0.999980\). The rational tangent replay
excludes every case at level \(q_0\) except the last case
\((r_1,w_1)=(0,1)\) for \(j=164,165\). In these two cases
\(P_j/Q_j\ge1.04\) and \(P_{j+1}/Q_{j+1}<0.84\), so the cell
identification is strict. The divided upper residuals at the tangent
bounds are less than \(9\cdot10^{-9}\).

The separated score bounds have second derivatives at most \(-0.14\) on
the split rectangles. Indeed \(2q_0/0.95^3>0.39\) and the majority
second derivative is below \(0.25\) by its explicit formula (the factor
\(s(1-s^2/n)^{k-1}\) increases on the box, \(k=(n-1)/2\)). Thus one can
subtract \(0.07\) times the squared Euclidean distance from the trial
point in each tangent bound. Any pair reaching \(q_0\) is within
\(0.00036\) of its screening point, hence within \(0.000361\) of the
corresponding Section 6 trial point. For the undiscounted all-magnitude
score at level \(q_0\) the latter tangents have divided upper residual
below \(10^{-21}\) before subtracting the same quadratic cost.

\textbf{Local comparison.} The following sharper comparison uses the
payoff coordinates of Section 3.8. Let \(\pi=x^2\), \(D_Z=U_Z-u\),
\(d_*=\log(1+1/z)\) and use \[
 f_*(y)=
 \begin{cases}
 c(z)e^{zy},&y\le d_*,\\
 1-e^{-y},&y>d_* .
 \end{cases}
\] The two pieces are tangent. The local comparison below needs only the
screened points inside each box. In particular the likelihood cutoff
conditions are inherited from screening, not asserted throughout the
enclosing box. On the boxes below the checker verifies \[
 E_x e^{zD_Z}<1-\pi,\qquad e^u-1>0.00084,\qquad
 \pi<0.0013,\qquad -0.006<D_Z^-<0<D_Z^+ .
\] Here \(D_Z^\pm\) are the increments on the two sign outcomes. For
\(y\le d_*\) the exponential majorizes both pieces, so even the failure
term of \(P_Y f_*\) dominates \(P_Z f_*\). For \(y\ge d_*+0.006\) both
sign arguments are on the ordinary payoff branch and the comparison
follows from the mean identity \(E_x e^{-D_Z}=e^u\) and the nonnegative
floor on the magnitude payoff. For intermediate \(y\), the magnitude
failure term alone exceeds the expected untruncated sign payoff by at
least \[
 (e^u-1)e^{-y}-\pi(1-e^{-y})
 > 0.00084(1-0.021)-0.0013\cdot0.021 .
\] Only the negative sign can add a correction. Its probability is below
one half, and on \([d_*-0.006,d_*]\) the second derivative of the
difference of the two pieces is at most \(z+1\). The correction is thus
at most \((z+1)0.006^2/4\), strictly smaller for \(z=68,70\). This
proves \(P_Y f_*\ge P_Z f_*\), giving an upper bound by induction over
every feedback tree.

At a screened point, \(P_j/Q_j\ge1.04\) and \(P_{j+1}/Q_{j+1}\le0.84\).
At counts through \(j\) the kernel correction vanishes since
\(1.04>1+1/z\). At \(j+1\) and above the mass under \(x\) decreases and
each likelihood ratio drops by a factor at most \(0.61\). Thus an upper
bound on the scaled improvement over the all-magnitude score is \[
 U=\frac{W c(z) P_{j+1}(P_{j+1}/Q_{j+1})^z}{1-0.61^z}.
\] On each centered box of coordinate radius \(r\) use the largest
\(X,D\) to bound \(W\), \(P_{j+1}\) above and \(Q_{j+1}\) below, since
the count lies between the two means throughout. The rational bounds are
as follows.

\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
Cell & Radius & Exponent & Upper bound on improvement \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
165 & 0.000361 & 68 & \(2.55\cdot10^{-13}\) \\
165 & 0.000020 & 68 & \(2.00\cdot10^{-15}\) \\
164 & 0.000361 & 68 & \(5.72\cdot10^{-12}\) \\
164 & 0.000060 & 68 & \(5.69\cdot10^{-14}\) \\
164 & 0.000002 & 70 & \(1.42\cdot10^{-14}\) \\
\end{longtable}

For each refinement \(10^{-21}+2U/0.55<0.07r_{\rm next}^2\), using
\(W\ge0.55/2\). This puts all pairs reaching \(q_0\) in the next box.
Cell 165 cannot match the constructive lower bound. In cell 164 subtract
the certified fixed deficit of at least \(1.12143520\cdot10^{-15}\) from
its final improvement bound. This gives the claimed upper limit. Neither
a unique adaptive pair nor a finite change in the full purchase
probability follows from this restricted result.

\subsection{Removing the box and obtaining a finite demand
gap}\label{removing-the-box-and-obtaining-a-finite-demand-gap}

\textbf{Theorem 5 (full state space).} Use the exact parameters of
Section 6.1, with \(n=100001\). The conclusions of Theorem 4 hold on the
full state domain at \(p=1\). Moreover, throughout the closed price
interval \[
 0.00884070506468\le C\le0.00884070506499
\] the minimizers are unique, \(0<p_F<p_A<1\), and \[
 1.8\cdot10^{-16}<p_A-p_F<6.21\cdot10^{-14}.
\] The fixed maximizing cell at its crossing stays 165. Here and below
cell \(j\) means \(j<\tau<j+1\) for the all-magnitude reference at the
maximizing pair, even under menu A. The adaptive maximizing cell at its
crossing changes once from 164 to 165, with both active at the switch.
The adaptive purchase curve has distinct one-sided slopes there. This
interval is certified inside the strict set, with no claim of
maximality.

\textbf{Global exclusion.} Put \(E(s)=e(s/B)\) locally in this proof. At
\(p=1\) discard the nonnegative overlap penalty and test level
\(q=0.16755\) by the sum of two copies of \(g(s)=E(s)-q/s\). Write
\(k=(n-1)/2\) and \(E'(s)=-c_0(1-s^2/n)^k\) as in Section 6. Then
\(s^2g'(s)=q-c_0s^2(1-s^2/n)^k\). The subtracted term increases up to
\(\sqrt{n/(k+1)}\) and decreases thereafter. The derivative of \(g\) is
positive at \(0.55\) and negative at \(0.95\). Hence the upper bound
outside the box follows from the values at \(0.55,0.95,B\). All three
are below \(-0.005\), using \(e(1)\le(1-b^2)^{n/2}\) by the affinity of
the two endpoint sign laws. On the box the tangent at \(0.745\) gives
\(g<0.004\) by concavity. A pair with either coordinate outside
therefore scores less than \(q\). Zero states cannot compete. This
proves the first assertion by Theorem 4.

\textbf{A short interval in the probability variable.} Write
\(\lambda=1-p\), \(V_i(\lambda)=BJ_i(1-\lambda)\),
\(T_0=3\cdot10^{-11}\). The slope of each scaled line is \[
 s(X,D)=W[1-E(X)-E(D)] .
\] It lies between zero and \(B/2<10\), so the exterior remains excluded
up to \(T_0\). In the box the increase divided by \(W\) is at most
\(T_0\). A replay of Section 6.2 with the stronger test of divided
residual below \(-10^{-9}\) in all discarded tangent cases passes. The
other coarse exclusions have larger margins. The fixed mixed lists
remain excluded by Section 6.1. In the two surviving cases the distance
from the screening point remains below \(0.00036\), since
\(0.07(0.00036)^2>9\cdot10^{-9}+T_0\).

For precision, use compact candidate sets given by the screening
rectangles, closed distance bounds and \(P_j/Q_j\ge1.04\),
\(P_{j+1}/Q_{j+1}\le0.84\). The lines on each set have slopes in the
following open ranges by coordinate monotonicity, using the two opposite
corners of the enclosing coordinate square: \[
 164:\ (0.211,0.2114),\qquad
 165:\ (0.212,0.2125).
\] These bounds hold for secants of each cell maximum by testing active
lines at either end. The fixed cell 165 starts ahead and has the larger
slopes. Its maximizing pair is unique by Section 4.5's level argument:
at the finite optimum the split boundaries are excluded by the tail
bounds, and replacing \(E\) by \(\lambda/2+(1-\lambda)E\) preserves
strict concavity after subtracting the level divided by the coordinate.

Let \(A_j\) be the adaptive maximum on the corresponding compact set. At
zero, \(A_{164}-A_{165}\) exceeds \((3.48-2)\cdot10^{-15}\) and is below
\(1.31\cdot10^{-14}\) by Section 6.2 and feasibility of the fixed
winner. This difference decreases with absolute secant slopes between
\(0.0006\) and \(0.0015\). Consequently it has exactly one zero
\(\lambda_s\), with \[
 9\cdot10^{-13}<\lambda_s<2.3\cdot10^{-11}.
\]

\textbf{A uniform positive gain.} At any fixed maximizing pair the
distance \(r\) to the rule 165 trial point satisfies \[
 0.07(0.55/2)r^2\le0.475\cdot10^{-21}+3T_0r .
\] Indeed the trial point scores above \(q_0\) at zero, the tangent
bound of Section 6.2 applies to the fixed maximum's intercept, and the
slope function is 3-Lipschitz by direct differentiation
(\(|\partial W|\le1\) in either coordinate and \(|E'|<0.4\)). Thus
\(r<10^{-7}\). Reserve 362 readings and switch to signs on prefix count
166, deciding positive there at 242 or more positive signs. The original
rule always decides negative there. Write \(M_s\) for the probability of
count 166 in \(n-362\) magnitudes at scaled argument \(s\) and \(H(p)\)
for the probability of at least 242 successes in 362 trials. The
improvement is \[
 W\left[M_X H((1+X/\sqrt n)/2)-M_D H((1-D/\sqrt n)/2)\right].
\] The count lies between the two prefix means throughout the trial
square. Hence both lower coordinates give a lower bound on the bracket
by binomial monotonicity on the respective sides of the mode as a
function of the success parameter. Direct rational evaluation gives a
scaled gain above \(3.9\cdot10^{-17}\), including the weight. Thus the
menus remain separated even after the cell switch.

For an upper bound while 164 wins, \(A_{164}-V_F\) is decreasing. When
165 wins, its active line has intercept at least \(q_0-0.0005 T_0\) by
comparison to the fixed line and the cell slope range. The first local
refinement in Section 6.2 still applies since \[
 10^{-21}+2(2.55\cdot10^{-13}+0.0005 T_0)/0.55
 <0.07(0.000020)^2 .
\] Thus its gain over the same pair's fixed rule is below
\(2\cdot10^{-15}\). Altogether
\(3.9\cdot10^{-17}<V_A-V_F<1.31\cdot10^{-14}\) throughout.

\textbf{Prices and the switch.} The displayed decimal interval lies
inside \[
 2\cdot10^{-14}\le BC-q_0\le6\cdot10^{-12}.
\] Both envelopes are below \(BC\) at zero and above it at \(T_0\). The
unique crossings are global minimizers by Section 2's regret formula:
every active slope in the \(\lambda\) coordinate is greater than \(BC\),
excluding larger \(\lambda\), and the purchase cost alone excludes
smaller \(\lambda\). At the fixed crossing divide the vertical gap by
the adaptive secant slope to obtain the probability bounds. At the left
decimal endpoint \(BC-q_0<1.8\cdot10^{-13}\), so both crossings are
below \(9\cdot10^{-13}\). At the right endpoint
\(BC-q_0>5\cdot10^{-12}\), so both exceed \(2.3\cdot10^{-11}\). Hence
\(V_A(\lambda_s)/B\) is interior. Convexity gives one-sided derivatives
of \(V_A\) and the disjoint slope intervals force a jump. Inverting
gives distinct one-sided derivatives of \(p_A\). The fixed curve is
differentiable there by uniqueness of its active pair and compactness.
The gap therefore also has a corner.

\subsection{Stability under perturbing the sign
sensor}\label{stability-under-perturbing-the-sign-sensor}

\textbf{Corollary.} Let \(b_0\) be the exact sensitivity in Section 6.1.
For every \(|b-b_0|\le10^{-17}\), including the rounded value
\(0.05994397832359436\), the entire decimal price interval of Theorem 5
satisfies \[
 0<p_F<p_A<1,\qquad
 1.8\cdot10^{-16}<p_A-p_F<6.4\cdot10^{-14}.
\] Both choices are unique. The fixed cell stays 165 and the adaptive
curve still has a corner where the maximizing cell changes from 164 to
165. These bounds give a sufficient neighborhood only.

\textbf{Keeping the coordinates fixed.} Use \(B_0=b_0\sqrt n\) for all
scaling in this subsection, also in the price \(B_0 C\). Fix the
physical pair \(x,-d\), so that the magnitude laws, the cells and the
screening sets are unchanged. Only sign probabilities change. For a
fixed tree under physical state \(s\), differentiate the probability of
any terminal event with respect to \(b\). The derivative is the
covariance of its indicator with the path log-likelihood derivative. The
latter is a sum of conditionally centered increments: zero at magnitude
steps and of conditional variance \(s^2/(1-b^2s^2)\) at sign steps. The
tree has finite depth, and any zero magnitude probabilities are
independent of \(b\). Thus Cauchy--Schwarz bounds the absolute
derivative by \[
 \frac{\sqrt n\,|s|}{2\sqrt{1-b^2s^2}}<159|s|
\] for nonzero \(s\), and it vanishes at zero. The same bound applies to
majority error. The overlap is the minimum sum of two statewise error
probabilities, so taking optima preserves the uniform Lipschitz bound,
even for a change of optimal tree.

Consequently the change in each scaled pair score, uniformly in purchase
probability, is at most \(2\cdot159 W(x+d)|b-b_0|\), where \(W=B_0w\).
This also bounds the change of its slope in \(\lambda\). Globally use
\(6400|b-b_0|\), and on the box use \(\eta=16\cdot10^{-17}\) since
\(B_0>18.9\), \(W\le0.475\) and \(x+d\le1.9/B_0\).

\textbf{Margins in the screening argument.} Two global errors plus
\(10T_0\) fit inside the exterior exclusion margin. On the box replace
the divided allowance \(T_0\) by \(T_0+2\eta/0.275\) in the screening
and radius checks. This remains below \(10^{-9}\) and, after adding
\(9\cdot10^{-9}\), below \(0.07(0.00036)^2\). Thus the nominal compact
candidate sets suffice for the perturbed problem. The fixed cell deficit
exceeds \(2\eta\). The separated fixed objective remains strictly
concave since the majority second derivative is at most
\(0.4(0.95)(1+10^{-17}/b_0)^3\) and the relevant level is at least
\(q_0-\eta\). In particular the rule 165 maximum is unique. At zero the
two adaptive cell values change by at most \(\eta\) each. The difference
decreases with absolute secant slopes between \(0.00059\) and
\(0.00151\), so \[
 7\cdot10^{-13}<\lambda_s<2.3\cdot10^{-11}.
\]

\textbf{Preserving a positive gap.} Subtracting two perturbation bounds
directly could erase the lower bound. Instead add \(2\eta\) to the right
side of the trial-distance inequality of Section 6.3 and obtain
\(r<2\cdot10^{-7}\). Apply the same 362-sign witness on this larger
square. The magnitude probabilities are unchanged. The positive state's
sign tail is smallest and the negative state's sign tail largest at the
lowest sensitivity. Evaluating the bounds at both lower coordinates and
\(b_0-10^{-17}\) still yields a gain above \(3.9\cdot10^{-17}\). The
nominal vertical upper bound increases by at most \(2\eta\).

For the crossing argument use slopes between \(0.21099\) and
\(0.21251\). At the left decimal endpoint \(B_0 C-q_0<10^{-13}\), so
even the earlier switch bound places the crossing before the switch. At
the right endpoint the lower price offset \(5\cdot10^{-12}\) again puts
it after the switch. The margins at \(\lambda=0,T_0\) cover the
perturbation, so the inverse-slope argument proves the corollary.

\textbf{Reproduction of the finite assertions.} The source archive
includes the scripts and input tables in the folder \texttt{anc/}. From
that folder run \texttt{python\ replay.py} with Python 3.9 or later and
assertions enabled. For the small counterexample and the peak constants
run \texttt{python\ check55.py} and \texttt{python\ peak66.py}
separately. The count-rule bounds are in \texttt{exact61.py}, the kernel
constants and mixed-list exclusions in \texttt{constants62.py} and
\texttt{exact62.py}, and the path sum, screening and local refinements
in \texttt{lower63.py}, \texttt{screen64.py}, \texttt{upper63.py} and
\texttt{upper164.py}. The last two checks \texttt{verify64.py} and
\texttt{robust65.py} cover the price and perturbation inequalities. The
scripts check numerical inequalities used by the analytic arguments.
They neither enumerate all feedback trees nor constitute a formal
verification of the proofs.

\textbf{AI disclosure.} ChatGPT generated most of the manuscript,
mathematical arguments and verification code. Human review was partial
and did not cover the detailed proofs or code. The numerical checks do
not establish the asymptotic results.

\newpage

\section*{References}\label{references}
\addcontentsline{toc}{section}{References}

{[}1{]} A. Sadahiro (2026).
\href{https://hexagonmath.org/2612.04015v1}{Adaptive sensing and the
purchase threshold under minimax regret}. Hexagon 2612.04015v1.

{[}2{]} E. Sadler (2015).
\href{https://doi.org/10.1007/s11238-014-9442-3}{Minimax and the value
of information}. \emph{Theory and Decision} 78, 575--586.

{[}3{]} A. W. Harrow, A. Hassidim, D. W. Leung and J. Watrous (2010).
\href{https://arxiv.org/abs/0909.0256}{Adaptive versus nonadaptive
strategies for quantum channel discrimination}. \emph{Physical Review A}
81, 032339.

{[}4{]} M. Hayashi (2009).
\href{https://arxiv.org/abs/0804.0686}{Discrimination of two channels by
adaptive methods and its application to quantum system}. \emph{IEEE
Transactions on Information Theory} 55, 3807--3820.

{[}5{]} S. Nitinawarat, G. K. Atia and V. V. Veeravalli (2013).
\href{https://arxiv.org/abs/1205.0858}{Controlled sensing for
multihypothesis testing}. \emph{IEEE Transactions on Automatic Control}
58, 2451--2464.

{[}6{]} K. Hirano and J. R. Porter.
\href{https://arxiv.org/abs/2302.03117}{Asymptotic representations for
sequential decisions, adaptive experiments, and batched bandits}.
arXiv:2302.03117.

{[}7{]} X. Fan, I. Grama and Q. Liu.
\href{https://arxiv.org/abs/1503.06627}{A generalization of Cramér large
deviations for martingales}. arXiv:1503.06627.

{[}8{]} J. Dong, A. Roth and W. J. Su.
\href{https://arxiv.org/abs/1905.02383}{Gaussian differential privacy}.
arXiv:1905.02383.

{[}9{]} Q. Zheng, J. Dong, Q. Long and W. Su (2020).
\href{https://proceedings.mlr.press/v119/zheng20a.html}{Sharp
composition bounds for Gaussian differential privacy via Edgeworth
expansion}. \emph{PMLR} 119, 11420--11435.

{[}10{]} A. Smith and A. Thakurta.
\href{https://arxiv.org/abs/2210.17520}{Fully adaptive composition for
Gaussian differential privacy}. arXiv:2210.17520.

{[}11{]} L. Tran, A. Koskela, O. Räisä and A. Honkela.
\href{https://arxiv.org/abs/2602.06756}{\(f\)-Differential privacy
filters: Validity and approximate solutions}. arXiv:2602.06756.

{[}12{]} J. E. Kolassa and P. McCullagh (1990).
\href{https://galton.uchicago.edu/~pmcc/pubs/paper16.pdf}{Edgeworth
series for lattice distributions}. \emph{Annals of Statistics} 18,
981--985.

{[}13{]} F. Diener and M. Diener (2004).
\href{https://doi.org/10.1111/j.0960-1627.2004.00192.x}{Asymptotics of
the price oscillations of a European call option in a tree model}.
\emph{Mathematical Finance} 14, 271--293.

{[}14{]} NIST Digital Library of Mathematical Functions.
\href{https://dlmf.nist.gov/24.8\#i}{Section 24.8(i), Fourier series},
equation 24.8.1.

{[}15{]} MIT OpenCourseWare (2011).
\href{https://ocw.mit.edu/courses/6-262-discrete-stochastic-processes-spring-2011/3a66a6f27d359817e2a80a109c324cef_MIT6_262S11_lec22.pdf}{Random
walks and thresholds}. 6.262 Discrete Stochastic Processes, lecture 22.

{[}16{]} J. Blanchet and P. Glynn (2006).
\href{https://doi.org/10.1214/105051606000000042}{Complete corrected
diffusion approximations for the maximum of a random walk}. \emph{Annals
of Applied Probability} 16, 951--983.

{[}17{]} M. Naghshvar and T. Javidi.
\href{https://arxiv.org/abs/1211.2291}{Sequentiality and adaptivity
gains in active hypothesis testing}. arXiv:1211.2291.

{[}18{]} K. Adusumilli. \href{https://arxiv.org/abs/2210.15841}{How to
sample and when to stop sampling: The generalized Wald problem and
minimax policies}. arXiv:2210.15841, version 7.

\end{document}